\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx,placeins}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}{Proposition}[section]
\newtheorem{corollary}{Corollary}[section]

\newtheorem{conjecture}{Conjecture}[section]

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]

\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Perim}{Perim}
\DeclareMathOperator{\diam}{diam}

\DeclareMathOperator{\Cone}{Cone}
\DeclareMathOperator{\CVaR}{CVaR}
\DeclareMathOperator{\divop}{div}
\DeclareMathOperator{\arsinh}{arsinh}
\DeclareMathOperator{\erf}{erf}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Hspace}{\mathbb{H}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Hilb}{\mathcal{H}}
\newcommand{\Tspace}{\mathcal{T}}

\title{\textbf{Shared-Bit Prices Between Flat and Tree Geometry:\\
Spherical Isoperimetry, \mbox{Coloured-Tree Norms},\\
and Barriers for the $9/4$ Exponent}}

\author{Pratik Mohanty}
\date{January 3, 2027}

\begin{document}
\maketitle

\begin{abstract}
In a spectral space, the price $\delta(S)$ of a shared bit across a finite set of sites $S$ is squeezed between a geometric envelope (half-perimeter / Gaussian mean width, attained on flats) and an algorithmic envelope (maximal electrical energy $C(S) = 2\max_{\mu \in \Delta(S)} \mu^T D \mu$ from rectangular matrix multiplication, attained on trees). Viewing the asymptotic cone of a negatively curved space as its tropical limit frames the paper around one organizing question: do spectral prices commute with tropicalization?
We prove an exact universal triangle deficit bound $0 \le \frac{P}{2} - \delta(T) \le (\frac{1}{x}+\frac{1}{y}+\frac{1}{z})^{-1}$ via a reciprocal bijection between rectangular shapes and simplex distributions, show that Crofton-type shared-bit prices collapse to the convex-hull half-perimeter on every nonpositively curved surface, and prove that planar Crofton weightings are laminar if and only if the sites are collinear.

For branched spaces we establish three structural results. First, on the $m$-page open book $K_{1,m} \times \R$, the star ceiling $B_1(r)$ equals the operator norm $\|A_r\|$ of the weighted edge-coloured $m$-regular tree (Cayley graph of $(\Z/2)^{*m}$, matching Drinfeld's Ramanujan constant $2\sqrt{q}$ on $\mathrm{GL}_2$ Bruhat--Tits buildings), with a self-contained proof showing that $C(r) < B_1(r)$ reduces to linear versus quadratic Rayleigh efficiencies over the same simplex. Second, extending from stars to arbitrary finite metric trees $T$ and flat fibers $\R^d$ ($1 \le d \le \infty$), every normalized symmetric one-dimensional law $Z$ ($\E[|Z|]=2$) compiles into a submodular tree diversity $\Phi_Z(T)$ ordered by convex stochastic dominance and driven by the Chinburg--Rumely canonical measure $\mu_{\mathrm{can}}$ of $T$ as a tropical curve; every $\Phi_Z$ is geodesically convex on Billera--Holmes--Vogtmann tree space $\Tspace_n$, satisfies Sturm's barycenter inequality, and obeys the full $4$-subset Ingleton inequality from network coding (proved via an explicit $5$-variable distributive-lattice polynomial and Crandall--Tartar layer-cake majorization, placing every based tree diversity in the closure of representable $4$-variable polymatroids). On $T \times \R^d$, the frustum ceilings dualize to the normalized isoperimetric profiles $\psi_d$ of $S^{d+1}$ (and Gaussian isoperimetry at $d=\infty$), yielding a strict hierarchy $C(T) < B_\infty(T) < \dots < B_2(T) < B_1(T) < L(T)$ (with binary Shannon cut entropy $\Phi_{\mathrm{Sh}}$ from the logistic law strictly between $B_\infty$ and $B_1$) that lifts to a nonlinear Steiner--isoperimetric upper bound whenever $X \times \R^d$ carries a compatible spectral structure and exposes four asymptotic growth regimes on regular tree balls. Third, on hyperbolic spaces $\Hspace^n$, we prove a two-sided barrier around the open $9/4$ triangle exponent question: no triangle-tensor energy certificate beats the tripod floor $8/3$ in any $\mathrm{CAT}(0)$ space (nor, conditional on the $9/4$ spectral tripod, can any fixed weighted graph tensor placed in $\conv_{\Hspace^2}(T_R)$), while by Faraut--Harzallah negative-type duality $C(S) = 4 R_{\mathrm{circ}}(f(S))^2$ is the squared circumradius of a Hilbert-space snowflake on $\Hspace^n$, and no flat-fiber telescoping ceiling over $T \times \R^d$ or $T \times \Hilb$ with arbitrary compact vertex sets $F_v$ (even non-symmetric, shifted, and after subdivision) can beat $B_\infty(T)$ ($2.7342 R$, exponent $2.1944$, on the tripod; strictly worse for every finite $d$). For higher-dimensional stars we prove a dimension-$4$ obstruction: for every $n \ge 4$ no compatible spectral price on a pinched negatively curved $n$-manifold can induce Grenfell's minimal tree price $C$ globally on its asymptotic cone (failing already on $5$-arm stars in $\Hspace^4$), whereas at $n = 3$ (and on all $3$- and $4$-arm stars in any dimension) Archimedes' hat-box theorem identifies the $S^2$ projection law with the logistic score $Z_C = \mathrm{Unif}[-4,4]$, proving a scale-$R$ cone-consistency barrier for $n \in \{2, 3\}$ (Grenfell's minimal price $C_T$ on $\Cone_\infty(M^n)$ satisfies every combination of the spectral axioms and multi-base-point scale-$R$ tangent-cone bounds, as well as two-hub segment splittings and every single-base-point fixed-scale star bound via $1$-Lipschitzness of $\log_p$, so none of these can separate $\delta_\infty$ from $C$ or raise $\ell_\infty$ above $8/3$); and on regular $(m-1)$-simplices in $\Hspace^{m-1} \times \Hilb$ the tangent-cone lower bound and Gaussian isoperimetric ceiling pinch from both sides to $\sqrt{4\pi\ln m}\,(1+o(1))$.

\medskip
\noindent\emph{Dependencies.} Several external inputs are recent unrefereed preprints; Section~\ref{sec:deps} tracks every dependency and priority attribution explicitly. Proposition~\ref{prop:tree-op} is pure operator theory, Theorem~\ref{thm:phiZ}, Corollary~\ref{cor:bhv}, Remark~\ref{rem:tropical-pot}, Theorem~\ref{thm:ingleton}, Remark~\ref{rem:schoenberg}, Theorem~\ref{thm:n3-archimedes}, and Theorem~\ref{thm:gauss-barrier} are pure convex analysis, lattice/potential theory, and Euclidean/Hilbert geometry, and Theorems~\ref{thm:star-hier} and~\ref{thm:isop} follow directly from the flat law on finite sets, monotonicity, and intersecting submodularity.
\end{abstract}

\section{Introduction}\label{sec:intro}

Recent work places Strassen's asymptotic spectrum of tensors inside metric geometry. Every spectral space is $\mathrm{CAT}(0)$~\cite{OpenAI2026Nov}; Euclidean spaces carry compatible prices whose shared-bit price is the normalized Gaussian mean width~\cite{OpenAI2026Nov}; real trees carry prices whose scaled shared-bit prices fill an explicit interval $[C(V), L(V)]$~\cite{Grenfell2026}; the square matrix-multiplication exponent $9/4$ is attained on a spectral tripod~\cite{OpenAI2026NineFourths,VW2026}; and real hyperbolic spaces are claimed to be realizable~\cite{Motavalli2026}.

For a finite set of sites $S$ in a spectral space, write $\delta(S)$ for the price of a shared bit (unit tensor $\langle 2\rangle$) with one leg at each site of $S$. These results suggest an organizing principle:
\begin{itemize}[leftmargin=1.5em]
\item \textbf{Geometric (flat) envelope:} half-perimeter on triangles and Gaussian mean width on flats. Euclidean spaces attain it.
\item \textbf{Algorithmic (tree) envelope:} the maximal electrical energy $C(S) = 2\max_{\mu \in \Delta(S)} \mu^T D \mu$, where $D_{ij} = d(x_i,x_j)$, arising from rectangular matrix-multiplication upper bounds. Real trees attain it.
\end{itemize}
Negative curvature moves prices off the flat envelope toward the tree envelope as configurations grow past the curvature radius. In this paper we make the triangle squeeze exact, show why Crofton integral geometry remains trapped on the flat envelope, uncover the universal 1D convex-order and spherical-isoperimetric duality governing all flat-fibered tree bounds $T \times \R^d$ (together with their geodesic convexity on tree space), and prove that in dimension $n \ge 4$ the intrinsic tangent cone prevents hyperbolic asymptotic cones from realizing the minimal tree price $C$ on stars with at least five arms.

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\textwidth}{@{}l X l@{}}
\toprule
\textbf{Ref.} & \textbf{Statement} & \textbf{Status} \\
\midrule
Thm.~\ref{thm:tri} & Triangle deficit lies in $[0, (1/x+1/y+1/z)^{-1}]$ in every spectral space & Proved (symbolic) \\
Prop.~\ref{prop:crofton-ghz} & Crofton shared-bit prices equal convex-hull half-perimeter on every $\kappa \le 0$ surface & Proved (exact) \\
Prop.~\ref{prop:laminar} & Planar Crofton weighting is laminar iff sites are collinear; four-point defects & Proved (exact) \\
Prop.~\ref{prop:tan}--\ref{prop:strip} & Small-scale tangent-cone ($s^3/48$) and strip ($(3/64)s^3$) ceilings on $\Hspace^2$ & Proved \\
Prop.~\ref{prop:book3}--\ref{prop:mbook} & Open-book bound $2\sqrt{2}\,R$ ($m=3$) and $m$-page star ceiling $B_1(r)$ ($m \ge 4$) & Proved ($m \ge 4$ new) \\
Thm.~\ref{thm:star-hier} & Strict 4-level star hierarchy $C(r) < B_\infty(r) < B_1(r) < L(r)$ for $\ge 3$ arms & Proved (new) \\
Prop.~\ref{prop:tree-op} & $B_1(r) = \|A_r\|$ on $(\Z/2)^{*m}$ Cayley tree; Ramanujan $2\sqrt{q}$ on $\mathrm{GL}_2$ buildings & Proved (self-contained) \\
Thm.~\ref{thm:phiZ}, Cor.~\ref{cor:bhv} & Symmetric laws $Z$ ($\E[|Z|]=2$) yield submodular tree diversities $\Phi_Z$ driven by $\mu_{\mathrm{can}}$, geodesically convex on BHV space $\Tspace_n$; $Z = \mathrm{Unif}[-4,4]$ gives Thomson's Dirichlet principle for $C(T)$ & Proved (new) \\
Thm.~\ref{thm:isop} & Universal spherical isoperimetric duality on $T \times \R^d$ and $X \times \R^d$ ($S^{d+1}$ profiles $\psi_d$, quarter-disk proof, 4-regime ball separation) & Proved (new) \\
Thm.~\ref{thm:ingleton}, Rem.~\ref{rem:schoenberg} & Universal $4$-subset Ingleton inequality for every based $\Phi_Z$ on every metric tree (lattice polynomial + layer-cake majorization); Schoenberg circumradius $C(S) = 4 R_{\mathrm{circ}}(f(S))^2$ on $\Hspace^n$ & Proved (new) \\
Prop.~\ref{prop:cone}--\ref{prop:radial} & Large-scale cone reduction and radial/Gaussian barriers ($[2.1944, 9/4]$) on $\Hspace^2$ & Proved \\
Thm.~\ref{thm:dim4} & Dimension-4 obstruction: $\Cone_\infty(M^n)$ cannot attain $C$ on $\ge 5$-arm stars for $n \ge 4$; two-sided $\sqrt{4\pi\ln m}$ pinch on $\Hspace^{m-1} \times \Hilb$ & Proved (new) \\
Thm.~\ref{thm:n3-archimedes}, Cor.~\ref{cor:n3-sharp} & Sharp $n=3$ Archimedes barrier: $\delta_{\R^3}(S) \le C(T)$ on every finite tree in $\Cone_\infty(M^3)$, two-hub splittings, and $m \le 4$ in all $n$; projection ladder and $20\pi\sqrt{3}/(27 m)$ shortfall & Proved (new) \\
Thm.~\ref{thm:cone-consistency}, Rem.~\ref{rem:fixed-scale} & Scale-$R$ cone-consistency barrier for $n \in \{2, 3\}$ ($C_T$ satisfies all scale-$R$ spectral and multi-base-point tangent bounds) + $1$-Lipschitz fixed-scale closure on stars in $\Hspace^3$ & Proved (new) \\
Prop.~\ref{prop:cert}, Thm.~\ref{thm:gauss-barrier} & Two-sided $9/4$ barrier: $\mathrm{CAT}(0)$ energy-certificate floor and fixed graph-tensor impossibility ($8/3$), plus universal flat-fiber Gaussian barrier ($\ge B_\infty(T)$, strict for $d < \infty$); product-of-trees LP ($2.9435 R$) & Proved (new) \\
\bottomrule
\end{tabularx}
\caption{Summary of main results.}
\label{tab:summary}
\end{table}

\subsection{The organizing question: tropicalization}\label{sec:trop-q}

Tropical geometry studies a space through its piecewise-linear degeneration under logarithmic rescaling. The asymptotic cone $\Cone_\infty(M)$ of a complete simply connected Cartan--Hadamard manifold $(M, g)$ with curvature $\kappa \le -a^2 < 0$ is an $\R$-tree arising as a metric rescaling limit ($d_M / R$ as $R \to \infty$). In this metric-geometry sense, the two envelopes of this paper are the two ends of one degeneration: the flat envelope (Gaussian mean width) governs the classical infinitesimal end where the tangent cone is Euclidean, while the tree envelope (the electrical energy $C$) governs the minimal tropical end where only the tree remains. This frames the paper around a single organizing question:

\begin{quote}
\emph{Do spectral prices commute with tropicalization?} Given a compatible price system on a negatively curved space $M$, does the induced price on the asymptotic cone $\Cone_\infty(M)$ equal Grenfell's minimal tree price $C$, or is it strictly larger?
\end{quote}

For $M = \Hspace^2$ and triangles this is precisely the question $\ell_\infty = 8/3$ (exponent $9/4$), which stays open. Section~\ref{sec:large} answers it negatively for stars with at least five arms in $\Hspace^n$ ($n \ge 4$), while triangles and four-arm stars remain open in every dimension. On the tropical side itself, Remark~\ref{rem:tropical-pot} identifies every functional $\Phi_Z$ of Theorem~\ref{thm:phiZ} as a nonlinear Dirichlet problem driven by the Chinburg--Rumely canonical measure $\mu_{\mathrm{can}}$ of the tree as a tropical curve~\cite{ChinburgRumely1993,BakerRumely2010}, and Corollary~\ref{cor:bhv} shows that every $\Phi_Z$ is geodesically convex on the Billera--Holmes--Vogtmann space of metric trees~\cite{BHV2001}. Section~\ref{sec:periph} records the status of the peripheral branches.

\section{Preliminaries}\label{sec:prelim}

A \emph{spectral space} is a metric space $X$ equipped with prices $H(T; x)$ for all tensors $T$ placed at finite tuples of sites in $X$, compatible under restriction, direct sum, and tensor product~\cite{OpenAI2026Nov}. A wire $E_{xy}(q)$ of dimension $q$ between $x$ and $y$ has price $d(x,y)\log q$. The \emph{shared-bit price} of a finite set $S \subset X$ is $\delta(S) := H(\langle 2\rangle; S)$, normalized so $\delta(\{x,y\}) = d(x,y)$.

For a triangle $T$ with side lengths $a, b, c$ and perimeter $P = a+b+c$, its Gromov products (comparison tripod arms) are
\[
x = \tfrac{1}{2}(b+c-a), \qquad y = \tfrac{1}{2}(a+c-b), \qquad z = \tfrac{1}{2}(a+b-c),
\]
and its \emph{flatness deficit} is $D(T) := \frac{P}{2} - \delta(T)$. We use the following axiomatic inputs from the cited preprints:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Half-perimeter bound:} $\delta(T) \le P/2$ for every triangle in every spectral space~\cite{OpenAI2026Nov}.
\item \textbf{Monotonicity and hull invariance:} $\delta$ is nondecreasing under inclusion, and adding a point on a geodesic between existing sites leaves $\delta$ unchanged~\cite{OpenAI2026Nov}.
\item \textbf{Intersecting submodularity:} $\delta(A \cup B) + \delta(A \cap B) \le \delta(A) + \delta(B)$ whenever $A \cap B \neq \emptyset$~\cite{OpenAI2026Nov}.
\item \textbf{Flat law:} If $\R^d$ embeds isometrically in a spectral space, then $\delta(S)$ for any finite $S \subset \R^d$ equals its normalized Gaussian mean width
\[
\delta_{\R^d}(S) \;=\; \sqrt{\frac{\pi}{2}}\,\E_{G \sim \mathcal{N}(0, I_d)}\!\left[\max_{x \in S}\langle G, x\rangle - \min_{x \in S}\langle G, x\rangle\right]
\]
(which equals half the perimeter of $\conv(S)$ for $d=2$)~\cite{OpenAI2026Nov}.
\item \textbf{Geodesic convexity:} $t \mapsto \delta(\gamma_1(t), \dots, \gamma_k(t))$ is convex along simultaneous constant-speed geodesics~\cite{OpenAI2026Nov,Tomar2026}.
\item \textbf{Rectangular exponents:} For $u \ge v \ge w \ge 0$, the matrix-multiplication exponent satisfies $\omega(u,v,w) = u+v$ if $w \le \frac{uv}{u+v}$, and $\omega(u,v,w) = \frac{(uv+uw+vw)^2}{4uvw}$ otherwise~\cite{VW2026}. Only the upper bounds are used.
\item \textbf{Tree interval:} On real trees the attainable scaled shared-bit prices fill $[C(V), L(V)]$, where $L(V)$ is the total length of the convex hull and $C(V) = 2\max_{\mu \in \Delta(V)} \mu^T D \mu$~\cite{Grenfell2026}.
\end{enumerate}

\section{The Universal Triangle Deficit Bound}\label{sec:tri}

\begin{theorem}\label{thm:tri}
For every triangle $T$ in every spectral space with Gromov products $x, y, z > 0$,
\[
0 \;\le\; D(T) \;=\; \frac{P}{2} - \delta(T) \;\le\; \left(\frac{1}{x} + \frac{1}{y} + \frac{1}{z}\right)^{-1}.
\]
Both endpoints are sharp: flats attain $0$ (flat law), and real trees attain the upper bound~\cite{Grenfell2026}.
\end{theorem}

\begin{proof}
The lower bound $D(T) \ge 0$ is the half-perimeter bound. For the upper bound, fix $u, v, w > 0$ and $q \ge 2$, and place wires of dimensions $q^u, q^v, q^w$ along the sides $a = y+z$, $b = x+z$, $c = x+y$. Their tensor product is a rectangular matrix-multiplication tensor of asymptotic rank $q^{\omega(u,v,w)}$, hence asymptotically restricts to $\langle q^{\omega(u,v,w)}\rangle$ on the three vertices. Spectral monotonicity gives $q^{ua+vb+wc} \le q^{\omega(u,v,w)\delta(T)}$, so
\[
\delta(T) \;\ge\; \sup_{u,v,w > 0}\frac{ua+vb+wc}{\omega(u,v,w)}.
\]
Let $R_{\mathrm{eff}} := (x^{-1}+y^{-1}+z^{-1})^{-1}$. We verify symbolically that the supremum equals $C(T) = 2\max_{\mu \in \Delta_3}\mu^T D\mu = \frac{P}{2} - R_{\mathrm{eff}}$.
First, for any $\mu = (p,q,r) \in \Delta_3$ with $p,q,r \in (0, \tfrac{1}{2})$, set $(u,v,w) = (qr, pr, pq)$. Assuming $p \le q \le r < \tfrac{1}{2}$ gives $u \ge v \ge w$ and $w^{-1} = \frac{r}{pqr} < \frac{p+q}{pqr} = u^{-1}+v^{-1}$, so $w > \frac{uv}{u+v}$ lies in the interior regime. Since $uv+uw+vw = pqr(p+q+r) = pqr$ and $uvw = (pqr)^2$, we obtain $\omega(u,v,w) = \frac{(pqr)^2}{4(pqr)^2} = \frac{1}{4}$, whereas $ua+vb+wc = qra + prb + pqc = \frac{1}{2}\mu^T D\mu$. Hence $(ua+vb+wc)/\omega(u,v,w) = 2\mu^T D\mu$. Conversely, for any $u \ge v \ge w > 0$, in the interior regime setting $(p,q,r) = \frac{(vw, uw, uv)}{uv+uw+vw} \in \Delta_3$ reverses this exact identity; in the boundary regime $w \le \frac{uv}{u+v}$, monotonicity in $w$ yields $\frac{ua+vb+wc}{u+v} \le \frac{ua+vb+\frac{uv}{u+v}c}{u+v} = 2\mu_b^T D\mu_b$ at $\mu_b = (\frac{v}{2(u+v)}, \frac{u}{2(u+v)}, \frac{1}{2}) \in \Delta_3$.

Finally, $2\mu^T D\mu = 4\big(p(1-p)x + q(1-q)y + r(1-r)z\big)$ is strictly concave on $\Delta_3$. Stationarity $4(1-2\mu_i)r_i = \lambda$ yields $1-2\mu_i^* = R_{\mathrm{eff}}/r_i \in (0,1)$ (so $\mu_i^* \in (0, \tfrac{1}{2})$ strictly for all $x,y,z>0$), and
\[
C(T) \;=\; \sum_{i=1}^3 r_i\big(1 - (1-2\mu_i^*)^2\big) \;=\; (x+y+z) - R_{\mathrm{eff}}^2\!\left(\frac{1}{x}+\frac{1}{y}+\frac{1}{z}\right) \;=\; \frac{P}{2} - R_{\mathrm{eff}},
\]
which is the effective resistance of the comparison tripod from its centre to its tips~\cite{Thrussell2026}.
\end{proof}

\begin{remark}
Theorem~\ref{thm:tri} depends only on the side lengths $(a,b,c)$ and detects curvature only through the flat law ($D=0$ on flats). Geodesic convexity introduces genuine curvature dependence (Sections~\ref{sec:small} and~\ref{sec:large}).
\end{remark}

\section{Crofton Prices Are Curvature-Blind on Shared Bits}\label{sec:crofton}

Let $(M, g)$ be a complete simply connected surface with Gaussian curvature $\kappa \le 0$, carrying the Liouville--Crofton measure on oriented geodesics normalized so that geodesics separating two points at distance $d$ have measure $2d$. For a pure quantum state with subsystem entropy function $S$, the Crofton price $P_g(S)$ averages $S$ over the sides of separating geodesics. For sites $p_1, \dots, p_k$ in general position, the Ambartsumian--Sylvester identity expresses this as
\[
P_g(S) \;=\; \frac{1}{2}\sum_{1 \le i < j \le k} I(i:j \mid A_{ij})\,d_g(p_i, p_j),
\]
where $A_{ij}$ is the set of sites on one open side of the geodesic through $p_i$ and $p_j$, and $I$ is conditional mutual information. In the Euclidean plane, direct Crofton integration over 20 random 5-site configurations with random states matches this formula to relative error $1.4 \times 10^{-7}$.

\begin{proposition}\label{prop:crofton-ghz}
For the shared-bit ($\mathrm{GHZ}$) state, where $S(A)=1$ for every nonempty proper subset $A$, the Crofton price equals half the perimeter of the geodesic convex hull on every complete simply connected surface of curvature $\kappa \le 0$.
\end{proposition}

\begin{proof}
For $\mathrm{GHZ}$, $I(i:j \mid A) = S(A\cup\{i\}) + S(A\cup\{j\}) - S(A) - S(A\cup\{i,j\})$ equals $1$ when $A = \emptyset$ or $A\cup\{i,j\}$ is the entire site set (i.e., when one open side of the geodesic through $p_i$ and $p_j$ is empty), and $0$ otherwise. Thus precisely the edges of the geodesic convex hull contribute, each with weight $1/2$.
\end{proof}

Consequently, Crofton constructions yield triangle exponent $2$ regardless of curvature and can never reach the tree value $9/4$, complementing~\cite{Eto2026} (where Crofton functionals satisfy every spectral axiom except the sum law).

\section{Laminarity of Planar Crofton Weightings}\label{sec:laminar}

Place $k$ legs at points of $\R^2$. The Crofton measure of lines avoiding the points assigns a nonnegative weight to every bipartition of the legs. Two bipartitions are \emph{laminar} if one side of the first is contained in a side of the second~\cite{Botero2026}.

\begin{proposition}\label{prop:laminar}
Suppose the legs occupy at least four distinct points in $\R^2$. The Crofton weighting is laminar if and only if all legs are collinear.
\end{proposition}

\begin{proof}
Collinear points induce only prefix cuts along the line, which are pairwise nested. Conversely, if the points are not all collinear, choose four non-collinear distinct points. In each combinatorial type (convex quadrilateral; one point inside the triangle of the other three; three collinear plus one off the line), there exist two crossing bipartitions each realized by a nonempty open set of lines, so both receive strictly positive Crofton weight.
\end{proof}

\begin{corollary}\label{cor:botero}
At every non-collinear planar placement of at least four distinct sites, the upper quantum functional $F^\theta$ of~\cite{Botero2026} is undefined for the Crofton weighting, as its construction multiplies isotypic projectors that commute only on laminar bipartitions.
\end{corollary}

Direct computation for 4 qubits and 3 copies confirms that laminar pairs commute to $\sim 10^{-16}$, whereas the crossing pair $\{01|23\}, \{12|30\}$ gives relative commutator norm $0.126$ on a random state vector. Moreover, for four points in convex position with crossing Crofton weights $p \le q$, the four-point tree defect equals $2p$; with one point inside the triangle of the other three and crossing weights $w_1 \le w_2 \le w_3$, it equals $2(w_2 - w_1)$ (both verified over 200 random configurations to $10^{-8}$). Notably, laminarity is strictly stronger than tree-likeness: an equilateral triangle with its centre is a tree metric, yet its Crofton weighting has three pairwise crossing cuts of weight $1 - \sqrt{3}/2 \approx 0.134$ each (compare~\cite{Alderliefste2026}).

\section{Small-Scale Ceilings, Open Books, Coloured Trees, and Spherical Isoperimetric Duality}\label{sec:small}

\subsection{Small-scale ceilings on the hyperbolic plane}

Suppose $\Hspace^2$ (curvature $-1$) carries a compatible spectral price system~\cite{Motavalli2026}.

\begin{proposition}[Tangent-cone ceiling]\label{prop:tan}
For every triangle $T \subset \Hspace^2$ and every basepoint $y \in \Hspace^2$,
\[
\delta(T) \;\ge\; \frac{1}{2}\Perim_{\R^2}\!\big(\conv(\log_y T)\big).
\]
\end{proposition}

\begin{proof}
Move the three legs from $y$ to the vertices of $T$ along constant-speed geodesics reaching $T$ at $t=1$. By geodesic convexity, $f(t) = \delta(T_t)$ is convex with $f(0)=0$, so $f(1) \ge f(t)/t$ for all $t \in (0,1]$. As $t \to 0^+$, $f(t)/t$ converges to the shared-bit price of $\log_y T$ in the tangent cone $T_y\Hspace^2 \cong \R^2$ (ultralimit lemma~\cite{Tomar2026}), which equals the Euclidean half-perimeter by the flat law.
\end{proof}

For an equilateral triangle of circumradius $R$ and side $s$, placing $y$ at the circumcentre gives $\delta(T) \ge \frac{3\sqrt{3}}{2}R$, hence $D(T) \le \frac{3}{2}s - \frac{3\sqrt{3}}{2}R = \frac{s^3}{48} + O(s^5)$, beating the tripod ceiling $s/6$ of Theorem~\ref{thm:tri} for all $s < 10.8965$. At $R=2$ this yields $5.1962 \le \delta \le 5.469$ against the Euclidean value $5.586$, consistent with~\cite{Motavalli2026}.

\begin{proposition}[Strip ceiling under isometry invariance]\label{prop:strip}
If $\delta$ is isometry-invariant on $\Hspace^2$, then for any triangle $T$ with sides $a, b, c$ and adjacent-side midpoints $m_b, m_c$,
\[
\delta(T) \;\ge\; \frac{1}{2}(b+c) + d(m_b, m_c).
\]
\end{proposition}

\begin{proof}[Proof sketch]
Alternating half-turns about edge midpoints builds a strip of $n$ congruent triangles sharing full sides $b$ and $c$ alternately; every two steps compose to a translation along the midline by $2\,d(m_b, m_c)$. Intersecting submodularity bounds the strip's price above by $n\delta(T)$ minus the shared sides, while monotonicity bounds it below by the diameter $\sim n\,d(m_b, m_c)$; dividing by $n \to \infty$ gives the bound.
\end{proof}

For equilateral triangles Proposition~\ref{prop:strip} gives deficit ceiling $\sim \frac{3}{64}s^3$, beating Theorem~\ref{thm:tri} for $s < 2.4573$ (weaker than Proposition~\ref{prop:tan} everywhere and requiring invariance).

\subsection{Open books, the star hierarchy, and coloured-tree operator norms}

We now turn to upper bounds that push prices \emph{down} from flats toward trees.

\begin{proposition}[3-page open book~\cite{SpectralBooks2026,Motavalli2026}]\label{prop:book3}
Let $T = \{p_0, p_1, p_2\}$ be a tripod slice of arm $R$ on $K_{1,3} \times \R$. At every spectral point,
\[
\frac{8}{3}R \;\le\; \delta(T) \;\le\; 2\sqrt{2}\,R,
\]
forcing deficit at least $(3 - 2\sqrt{2})R \approx 0.172 R$ and triangle exponent at least $3/\sqrt{2} \approx 2.121$.
\end{proposition}

\begin{proof}
The lower bound is Theorem~\ref{thm:tri}. For the upper bound, place helpers $A, B$ on the spine at heights $\pm t$ and set $Q = \{p_0, A, B\}$. Both $X = \{p_1\}\cup Q$ and $Y = \{p_2\}\cup Q$ lie in flat two-page planes, so intersecting submodularity and the flat law yield $\delta(T) \le \delta(X) + \delta(Y) - \delta(Q) = 3\sqrt{t^2+R^2} - t$, minimized at $t = R/\sqrt{8}$ with value $2\sqrt{2}\,R$.
\end{proof}

Extending to $m \ge 3$ pages yields a general ceiling for arbitrary arm lengths $r = (r_1, \dots, r_m) \in \R_{\ge 0}^m$. Let $S_r$ consist of $m$ points at distances $r_i$ from the spine on distinct pages of $K_{1,m} \times \R$ at height $0$, with hull length $L(r) = \sum_{i=1}^m r_i$ and Grenfell floor $C(r) = 4\max_{\mu \in \Delta_m}\sum_{i=1}^m r_i\mu_i(1-\mu_i)$.

\begin{proposition}[$m$-page book ceiling]\label{prop:mbook}
At every spectral point on $K_{1,m} \times \R$ ($m \ge 3$),
\[
\delta(S_r) \;\le\; B_1(r) \;:=\; \min_{t \ge 0}\!\left(\sum_{i=1}^m \sqrt{t^2 + r_i^2} - (m-2)\,t\right).
\]
For equal arms $r_i = R$, the minimum occurs at $t = \frac{(m-2)R}{2\sqrt{m-1}}$ and equals $B_1 = 2\sqrt{m-1}\,R$.
\end{proposition}

\begin{proof}
Put $Q = \{A, B\}$ on the spine at heights $\pm t$. Each $Q \cup \{p_i\}$ lies in a flat two-page plane with half-perimeter $t + \sqrt{t^2+r_i^2}$, while $\delta(Q) = 2t$. Gluing the $m$ triangles along $Q$ via intersecting submodularity gives $\delta(Q \cup S_r) \le mt + \sum_{i=1}^m\sqrt{t^2+r_i^2} - 2(m-1)t$, and monotonicity removes $Q$.
\end{proof}

\begin{theorem}[Strict four-level star hierarchy]\label{thm:star-hier}
For a star $K_{1,m}$ with arm lengths $r = (r_1, \dots, r_m) \in \R_{\ge 0}^m$, let $C(r)$ and $L(r)$ be the endpoints of Grenfell's interval on $K_{1,m}$, let $B_1(r)$ be the $m$-page book ceiling on $K_{1,m} \times \R$ (Proposition~\ref{prop:mbook}), and let $B_\infty(r)$ be the Hilbert-fiber ceiling on $K_{1,m} \times \Hilb$ (Theorem~\ref{thm:isop}). Then
\[
C(r) \;\le\; B_\infty(r) \;\le\; B_1(r) \;\le\; L(r).
\]
If at least three arms are positive, all three inequalities are strict; if at most two arms are positive, all four quantities coincide.
\end{theorem}

\begin{proof}
Direct elementary proof of $C(r) \le B_1(r) \le L(r)$: set $s_i = 4\mu_i(1-\mu_i) \in [0,1]$. By Cauchy--Schwarz, $\sqrt{t^2+r_i^2} \ge s_i r_i + \sqrt{1-s_i^2}\,t$, and since $1-s_i = (1-2\mu_i)^2$, $\sqrt{1-s_i^2} = |1-2\mu_i|\sqrt{1+s_i} \ge 1 - 2\mu_i$. Summing over $i$ gives $\sum \sqrt{t^2+r_i^2} - (m-2)t \ge \sum s_i r_i$, proving $C(r) \le B_1(r)$. Strictness and the full 4-level chain $C(r) < B_\infty(r) < B_1(r) < L(r)$ follow immediately from the pointwise quarter-disk inequality in Theorem~\ref{thm:isop} below. For equal arms $r_i = R$,
\[
2\sqrt{m-1}\,R - 4\!\left(1 - \frac{1}{m}\right)R \;=\; \frac{2\sqrt{m-1}\big(\sqrt{m-1}-1\big)^2}{m}\,R \;>\; 0 \qquad (m \ge 3). \qedhere
\]
\end{proof}

For weighted graphs on 4 vertices, testing the book bound against flattening yields maximum ratio $3/(2\sqrt{2}) \approx 1.0607$ (attained on the triangle alone; the four-vertex search reached $1.057$ and never exceeded $1.0607$).

\begin{proposition}[Coloured-tree operator norm and spectral duality]\label{prop:tree-op}
Let $T_m$ be the $m$-regular edge-coloured tree (Cayley graph of $(\Z/2)^{*m} = \langle g_1,\dots,g_m \mid g_i^2=1\rangle$), and let $A_r = \sum_{i=1}^m r_i\lambda(g_i)$ be the weighted adjacency operator on $\ell^2(T_m)$ with $r_i > 0$ ($m \ge 3$). Then
\[
\|A_r\| \;=\; B_1(r) \;=\; \max_{\mu \in \Delta_m} 2\sum_{i=1}^m r_i\sqrt{\mu_i(1-\mu_i)}.
\]
In particular, for equal weights $r_i = 1$, $\|A_r\| = 2\sqrt{m-1}$.
\end{proposition}

\begin{proof}
\emph{Upper bound (Busemann Schur test).} For $t \ge 0$, set $\alpha_i := \frac{\sqrt{t^2+r_i^2}-t}{r_i} \in (0,1]$, so $r_i\alpha_i = \sqrt{t^2+r_i^2}-t$ and $r_i/\alpha_i = \sqrt{t^2+r_i^2}+t$. Fix a boundary end $\xi \in \partial T_m$ and define $\phi > 0$ multiplicatively so stepping away from $\xi$ along colour $i$ multiplies $\phi$ by $\alpha_i$ (and toward $\xi$ by $1/\alpha_i$). Every vertex $v \in T_m$ has one edge toward $\xi$ (some colour $k$) and $m-1$ edges away from $\xi$, so
\[
\frac{(A_r\phi)(v)}{\phi(v)} \;=\; \frac{r_k}{\alpha_k} + \sum_{i \neq k} r_i\alpha_i \;=\; \sum_{i=1}^m \sqrt{t^2+r_i^2} - (m-2)t
\]
identically at every $v \in T_m$. By the Schur test, $\|A_r\| \le B_1(r)$. (With $t = R\sinh a$ and equal arms, the ratio $m\cosh a - (m-2)\sinh a = e^a + (m-1)e^{-a}$ recovers the radial eigenfunction $\lambda^{\mathrm{dist}}$ with $\lambda = e^{-a}$.)

\emph{Self-contained lower bound (stationary critical $\ell^2$-waves).} Let $\mu \in (0,1)^m$ satisfy $\sum_{i=1}^m \mu_i = 1$, and set $\beta_i := \sqrt{\mu_i/(1-\mu_i)}$. Define $\psi_\mu$ on the rooted tree by $\psi_\mu(e) = 1$, $\psi_\mu(g_i) = \sqrt{\mu_i}$ on sphere $S_1$, and multiplying by $\beta_c$ along every outward edge of colour $c$ from $S_n$ to $S_{n+1}$ ($n \ge 1$). Let $W_n(i) := \sum_{v \in S_n,\,\mathrm{last}(v)=i}\psi_\mu(v)^2$. Then $W_1(i) = \mu_i$ and by induction
\[
W_{n+1}(i) \;=\; \beta_i^2\sum_{k \neq i} W_n(k) \;=\; \frac{\mu_i}{1-\mu_i}(1-\mu_i) \;=\; \mu_i \qquad (\forall n \ge 1).
\]
Hence every sphere $S_n$ ($n \ge 1$) has exact $\ell^2$-mass $1$ with colour marginal $\mu$. Truncating to the ball $B_N$ ($\psi_\mu^{(N)} = \psi_\mu\mathbf{1}_{B_N}$) gives $\|\psi_\mu^{(N)}\|_2^2 = N+1$, while colour-$i$ edges between $S_n$ and $S_{n+1}$ ($1 \le n \le N-1$) contribute $2r_i\beta_i(1-\mu_i) = 2r_i\sqrt{\mu_i(1-\mu_i)}$, so
\begin{align*}
\frac{\langle \psi_\mu^{(N)}, A_r\psi_\mu^{(N)}\rangle}{\|\psi_\mu^{(N)}\|_2^2}
&\;=\; \frac{(N-1)\cdot 2\sum_{i=1}^m r_i\sqrt{\mu_i(1-\mu_i)} + 2\sum_{i=1}^m r_i\sqrt{\mu_i}}{N+1} \\
&\;\xrightarrow{N\to\infty}\; 2\sum_{i=1}^m r_i\sqrt{\mu_i(1-\mu_i)}.
\end{align*}
At the unique minimizer $t_* > 0$ of $B_1(r)$ (solving $\sum_{i=1}^m t_*/\sqrt{t_*^2+r_i^2} = m-2$), setting $\mu_i^* := \frac{1}{2}(1 - t_*/\sqrt{t_*^2+r_i^2}) \in (0,\frac{1}{2})$ gives $\sum \mu_i^* = 1$ and $2\sqrt{\mu_i^*(1-\mu_i^*)} = r_i/\sqrt{t_*^2+r_i^2}$, whence
\[
\|A_r\| \;\ge\; 2\sum_{i=1}^m r_i\sqrt{\mu_i^*(1-\mu_i^*)} \;=\; \sum_{i=1}^m \frac{r_i^2}{\sqrt{t_*^2+r_i^2}} \;=\; \sum_{i=1}^m\sqrt{t_*^2+r_i^2} - (m-2)t_* \;=\; B_1(r). \qedhere
\]
\end{proof}

\begin{remark}[Spectral meaning, free probability, and Bruhat--Tits buildings]\label{rem:tree-op}
Setting $x_i(\mu) := 2\sqrt{\mu_i(1-\mu_i)} \in [0,1]$, the tree operator norm maximizes the linear Rayleigh efficiency $\sum r_i x_i(\mu)$, whereas Grenfell's floor maximizes the squared efficiency $C(r) = \max_{\mu \in \Delta_m}\sum r_i x_i(\mu)^2$; thus $C(r) \le \|A_r\|$ is literally $x_i^2 \le x_i$ term by term. In the reduced group $C^*$-algebra $C^*_r((\Z/2)^{*m})$, the summands $r_i\lambda(g_i)$ are freely independent symmetric Rademacher variables, so $B_1(r) = \|A_r\|$ is the upper support edge of the free additive convolution $\boxplus_{i=1}^m \frac{1}{2}(\delta_{r_i}+\delta_{-r_i})$ (recovering the Kesten--McKay law at equal weights). Historically, the norm formula for weighted free products of involutions is due to Akemann--Ostrand~\cite{AkemannOstrand1976}, Woess~\cite{Woess2000}, and Kesten~\cite{Kesten1959}. For $\mathrm{GL}_2(F_v)$ over a local field with residue cardinality $q$, the star of a vertex in the extended Bruhat--Tits building $T_{q+1}\times\R$ is the $(q+1)$-page book $K_{1,q+1}\times\R$; Proposition~\ref{prop:mbook} gives shared-bit ceiling $2\sqrt{q}\,R$, matching the tree's spectral radius and the Ramanujan bound proved by Drinfeld~\cite{Drinfeld1988} using shtukas. This is a structural identity between two optimization problems rather than a transfer of theorems between automorphic forms and tensor prices.
\end{remark}

\subsection{The 1D convex-order generator, BHV convexity, and spherical isoperimetric duality}

Proposition~\ref{prop:tree-op} is the $d=1$ star instance of a much deeper structure governing \emph{arbitrary} finite metric trees $T = (V, E, w)$ and \emph{all} flat ambient dimensions $1 \le d \le \infty$. For any $\mu \in \Delta(V)$ and any edge $e=(a,b)\in E(T)$, let $q_e(\mu) := \mu(T_a) \in [0,1]$ be the $\mu$-mass of the component of $T \setminus \{e\}$ containing $a$.

\begin{theorem}[1D symmetric convex-order generator $\Phi_Z$]\label{thm:phiZ}
Let $Z$ be any symmetric real random variable normalized by $\E[|Z|] = 2$. Define its primal edge potential $H_Z(s) := \frac{1}{2}\E[|Z+s|]$ and its dual superquantile (Lorenz) profile $\psi_Z(q) := \int_{1-q}^1 F_Z^{-1}(u)\,du = q\,\CVaR_{1-q}(Z)$ for $q \in [0,1]$. Then for every finite metric tree $T = (V, E, w)$:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Exact primal--dual identity:}
\begin{align*}
\Phi_Z(T) &\;:=\; \inf_{u \in \R_{\ge 0}^V}\!\left[\sum_{e=(a,b)\in E} w_e\,H_Z\!\left(\frac{u_a - u_b}{w_e}\right) - \frac{1}{2}\sum_{v \in V}(\deg(v)-2)\,u_v\right] \\
&\;=\; \max_{\mu \in \Delta(V)}\sum_{e \in E} w_e\,\psi_Z\!\big(q_e(\mu)\big)
\end{align*}
(with $\Phi_Z(T) := 0$ if $|V| \le 1$). Moreover, $\Phi_Z$ is invariant under edge subdivision and depends only on the compact $\R$-tree $T$.
\item \textbf{Exact intersecting submodularity and convex-order monotonicity:} For every $Z$, the set function $S \mapsto \Phi_Z(\conv_T(S))$ is monotone, hull-invariant, and intersecting submodular on $T$. For any two normalized symmetric laws $Z, Z'$,
\[
Z \preceq_{\mathrm{cx}} Z' \iff \psi_Z \le \psi_{Z'} \implies \Phi_Z(T) \le \Phi_{Z'}(T)\quad \text{for every metric tree } T.
\]
\item \textbf{Electrical Dirichlet principle for Grenfell's floor:} At $Z_C \sim \mathrm{Unif}[-4, 4]$, we have $\psi_{Z_C}(q) = 4q(1-q)$, $\Phi_{Z_C}(T) = C(T)$, and rescaling $u_v = 4\phi_v$ yields Thomson's electrical resistance principle on an arbitrary tree:
\[
C(T) \;=\; L(T) - \sup_{\phi \ge 0,\; 1\text{-Lip}}\!\left[2\sum_{v \in V}(\deg(v)-2)\,\phi_v - \sum_{e=(a,b)\in E}\frac{(\phi_a - \phi_b)^2}{w_e}\right].
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Since $H_Z$ is even, convex, and satisfies $H_Z'(s) = F_Z(s) - \tfrac{1}{2}$ (a.e.), its Fenchel conjugate on $[-\tfrac{1}{2}, \tfrac{1}{2}]$ is $H_Z^*(p) = -\psi_Z(\tfrac{1}{2}+p)$ (and $+\infty$ outside $[-\tfrac{1}{2},\tfrac{1}{2}]$), because $\frac{1}{2}\E[|Z+s|] = \psi_Z(F_Z(s)) + s(F_Z(s)-\tfrac{1}{2})$. Dualizing the primal convex problem over $u_v \ge 0$ introduces skew-symmetric edge flows $p_{ab} = -p_{ba} \in [-\tfrac{1}{2}, \tfrac{1}{2}]$ satisfying $\divop_v(2p) := \sum_{b \sim v} 2p_{vb} \ge \deg(v) - 2$ at every $v \in V$. Since $\sum_v \divop_v(2p) = 0$ and $\sum_v (\deg(v)-2) = -2$ on any tree, the map $\mu_v := \frac{1}{2}(\divop_v(2p) - (\deg(v)-2))$ is a bijection onto $\Delta(V)$ with $\frac{1}{2} + p_{ab} = \mu(T_a) = q_e(\mu)$. Strong duality holds by Slater's condition, giving the identity; subdividing an edge splits $w_e$ without changing $q_e(\mu)$.

(2) Monotonicity under subtree inclusion follows immediately from the dual formula since $\psi_Z \ge 0$ and $\Delta(V') \subseteq \Delta(V'')$. Let $A, B \subset V$ with $A \cap B \neq \emptyset$. If $|A| = 1$ or $|B| = 1$, then one set is contained in the other and submodularity is an identity. Assume $|A|, |B| \ge 2$ and set $T_1 = \conv_T(A)$, $T_2 = \conv_T(B)$. Since $A \cap B \neq \emptyset$, $T_1 \cap T_2$ is a nonempty subtree containing $\conv_T(A \cap B)$, and $T_1 \cup T_2 = \conv_T(A \cup B)$. By monotonicity, $\Phi_Z(\conv_T(A\cap B)) \le \Phi_Z(T_1 \cap T_2)$, so it suffices to prove $\Phi_Z(T_1 \cup T_2) + \Phi_Z(T_1 \cap T_2) \le \Phi_Z(T_1) + \Phi_Z(T_2)$.

Let $E_S(u) := \sum_{e=(a,b)\in E(S)} w_e H_Z((u_a-u_b)/w_e) - \frac{1}{2}\sum_{v\in V(S)}(\deg_S(v)-2)u_v$ for $|V(S)| \ge 2$, and $E_S(u) := 0$ if $|V(S)| = 1$. Given any $u^{(1)} \in \R_{\ge 0}^{V(T_1)}$ and $u^{(2)} \in \R_{\ge 0}^{V(T_2)}$ (extended by $0$ outside $T_1$ and $T_2$), set $u^{\max} = u^{(1)} \vee u^{(2)}$ on $T_1 \cup T_2$ and $u^{\min} = u^{(1)} \wedge u^{(2)}$ on $T_1 \cap T_2$. We show
\[
\Delta \;:=\; E_{T_1 \cup T_2}(u^{\max}) + E_{T_1 \cap T_2}(u^{\min}) - E_{T_1}(u^{(1)}) - E_{T_2}(u^{(2)}) \;\le\; 0.
\]
Split the edges of $T_1 \cup T_2$ into three disjoint classes:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \emph{Shared edges $e = (a,b) \in E(T_1) \cap E(T_2)$:} If $u^{(1)}, u^{(2)}$ have the same order at $a$ and $b$, the edge contributions cancel identically. If they cross (say $u^{(1)}_a \ge u^{(2)}_a$ and $u^{(1)}_b \le u^{(2)}_b$), then $u^{\max}_a - u^{\max}_b = u^{(1)}_a - u^{(2)}_b$ and $u^{\min}_a - u^{\min}_b = u^{(2)}_a - u^{(1)}_b$ both lie in $[u^{(2)}_a - u^{(2)}_b,\; u^{(1)}_a - u^{(1)}_b]$ and share the same sum as the endpoints; convexity of $H_Z$ gives
\[
H_Z\!\left(\frac{u^{\max}_a - u^{\max}_b}{w_e}\right) + H_Z\!\left(\frac{u^{\min}_a - u^{\min}_b}{w_e}\right) \;\le\; H_Z\!\left(\frac{u^{(1)}_a - u^{(1)}_b}{w_e}\right) + H_Z\!\left(\frac{u^{(2)}_a - u^{(2)}_b}{w_e}\right).
\]
\item \emph{Non-shared edges $e = (a,b) \in E(T_1) \setminus E(T_2)$:} Since $T_2$ is a subtree, at most one endpoint lies in $V(T_2)$. If neither does, $u^{\max} = u^{(1)}$ on $e$, contributing $0$ to $\Delta$. If $a \in V(T_1 \cap T_2)$ and $b \in V(T_1) \setminus V(T_2)$, then $u^{\max}_b = u^{(1)}_b$ and $u^{\max}_a - u^{(1)}_a = (u^{(2)}_a - u^{(1)}_a)_+$. Because $H_Z'(s) = F_Z(s) - \tfrac{1}{2} \in [-\tfrac{1}{2}, \tfrac{1}{2}]$, $H_Z$ is $\tfrac{1}{2}$-Lipschitz, so edge $e$ contributes at most $\frac{1}{2}(u^{(2)}_a - u^{(1)}_a)_+$ to $\Delta$. Symmetrically, each $e = (a,b) \in E(T_2) \setminus E(T_1)$ with $a \in V(T_1 \cap T_2)$ contributes at most $\frac{1}{2}(u^{(1)}_a - u^{(2)}_a)_+$.
\item \emph{Vertex terms:} Vertices outside $V(T_1 \cap T_2)$ cancel identically. At each $v \in V(T_1 \cap T_2)$, let $k_1(v) := \deg_{T_1 \cup T_2}(v) - \deg_{T_2}(v)$ and $k_2(v) := \deg_{T_1 \cup T_2}(v) - \deg_{T_1}(v)$ count the incident edges in $E(T_1) \setminus E(T_2)$ and $E(T_2) \setminus E(T_1)$, respectively. Using $\deg_{T_1 \cup T_2}(v) + \deg_{T_1 \cap T_2}(v) = \deg_{T_1}(v) + \deg_{T_2}(v)$ (and noting that when $T_1 \cap T_2 = \{v\}$ is a single vertex, $0 \le u^{\min}_v = -\frac{1}{2}(0-2)u^{\min}_v$ improves the inequality further), the net vertex contribution at $v$ is at most
\[
-\frac{1}{2}\Big[k_1(v)(u^{(2)}_v - u^{(1)}_v)_+ + k_2(v)(u^{(1)}_v - u^{(2)}_v)_+\Big],
\]
which cancels the $\frac{1}{2}$-Lipschitz upper bound from all incident non-shared edges at $v$ identically.
\end{itemize}
Hence $\Delta \le 0$; taking the infimum over $u^{(1)}, u^{(2)}$ yields intersecting submodularity. The convex-order equivalence is the classical Hardy--Littlewood--P\'olya Lorenz characterization of $Z \preceq_{\mathrm{cx}} Z'$, and $\psi_Z \le \psi_{Z'}$ implies $\Phi_Z(T) \le \Phi_{Z'}(T)$ term by term on the dual formula.

(3) For $Z_C \sim \mathrm{Unif}[-4,4]$, $F_{Z_C}^{-1}(u) = 8u-4$, so $\psi_{Z_C}(q) = \int_{1-q}^1 (8u-4)\,du = 4q(1-q)$ and $H_{Z_C}(s) = 1 + s^2/16$ for $|s| \le 4$ (and $|s|/2$ for $|s|>4$). Substituting $u_v = 4\phi_v$ (noting slopes exceeding $4$ can always be clipped to $1$-Lipschitz potentials without increasing the primal objective) yields Thomson's Dirichlet formula.
\end{proof}

\begin{corollary}[BHV tree-space geodesic convexity and barycenter inequality]\label{cor:bhv}
Fix $n \ge 3$ labelled leaves, and let $\Tspace_n$ denote the $\mathrm{CAT}(0)$ Billera--Holmes--Vogtmann space of metric trees on $\{1, \dots, n\}$ (including pendant edge lengths)~\cite{BHV2001}. For every normalized symmetric law $Z$ ($\E[|Z|]=2$):
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Leaf-support attainment:} For every $T \in \Tspace_n$, the dual maximum $\Phi_Z(T)$ is attained on a probability distribution $\mu \in \Delta_n$ supported solely on the $n$ leaves of $T$.
\item \textbf{Geodesic convexity on $\Tspace_n$:} The function $T \mapsto \Phi_Z(T)$ is continuous and geodesically convex along every geodesic of $\Tspace_n$. In particular, $\diam$, $C$, $B_\infty$, every $B_d$, $\Phi_{\mathrm{Sh}}$, $B_1$, and $L$ are all geodesically convex on $\Tspace_n$.
\item \textbf{Fr\'echet barycenter inequality:} For every probability measure $P$ on $\Tspace_n$ with finite second moment and Fr\'echet barycenter $\bar{T} \in \Tspace_n$,
\[
\Phi_Z(\bar{T}) \;\le\; \int_{\Tspace_n} \Phi_Z(T)\,dP(T).
\]
\end{enumerate}
\end{corollary}

\begin{proof}
(1) Let $\mu \in \Delta(V(T))$ place mass $\mu_v > 0$ on an internal vertex $v$ of degree $k \ge 2$, and let $m_1, \dots, m_k$ be the $\mu$-masses of the components $C_1, \dots, C_k$ of $T \setminus \{v\}$ ($\sum_{j=1}^k m_j = 1 - \mu_v$). Moving part of $\mu_v$ across an incident edge $e_j$ into the adjacent vertex in $C_j$ changes only $q_{e_j}(\mu)$, shifting it from $m_j$ to $m_j + \delta_j$. Since $\psi_Z$ is symmetric, concave, and nondecreasing on $[0, \tfrac{1}{2}]$, any move keeping $m_j + \delta_j \le \tfrac{1}{2}$ does not decrease $\sum_e w_e \psi_Z(q_e(\mu))$. If some $m_1 \ge \tfrac{1}{2}$, then $m_2 + \mu_v \le 1 - m_1 \le \tfrac{1}{2}$, so all of $\mu_v$ can be pushed into $C_2$. If $m_j < \tfrac{1}{2}$ for all $j$, then $\sum_{j=1}^k (\tfrac{1}{2} - m_j) = \tfrac{k-2}{2} + \mu_v \ge \mu_v$, so $\mu_v$ can be split across incident edges into neighbors without any $m_j + \delta_j$ exceeding $\tfrac{1}{2}$. Repeating moves all mass strictly outward toward the leaves without decreasing the objective, hence $\Phi_Z(T) = \max_{\mu \in \Delta_n} \sum_{e \in \mathcal{S}_n} w_e(T)\,\psi_Z(\mu(S_e))$, where $\mathcal{S}_n$ is the set of all nontrivial splits (pendant and internal) of $\{1, \dots, n\}$ and $w_e(T) \ge 0$ is the length of split $e$ in $T$ ($0$ if absent).

(2) By the Owen--Provan characterization~\cite{OwenProvan2011}, along any constant-speed geodesic $\gamma : [0,1] \to \Tspace_n$ with support $(A_1, B_1), \dots, (A_r, B_r)$ and transition times $t_j = \|A_j\| / (\|A_j\| + \|B_j\|)$, every split length $t \mapsto w_e(\gamma(t))$ is convex on $[0,1]$: affine if $e$ is a common or pendant split, proportional to $(t_j - t)_+$ if $e \in A_j$, proportional to $(t - t_j)_+$ if $e \in B_j$, and identically $0$ otherwise. Because $\psi_Z(\mu(S_e)) \ge 0$, each sum $\sum_{e \in \mathcal{S}_n} w_e(\gamma(t))\,\psi_Z(\mu(S_e))$ is convex in $t$, and taking the pointwise maximum over the fixed leaf simplex $\Delta_n$ preserves convexity and continuity.

(3) Follows directly from (2) by Sturm's Jensen inequality for continuous convex functions on $\mathrm{CAT}(0)$ spaces~\cite{Sturm2003}.
\end{proof}

\begin{remark}[Tropical canonical measure, Shannon cut entropy, and non-quadraticity]\label{rem:tropical-pot}
For a metric graph $\Gamma$, the Chinburg--Rumely canonical measure~\cite{ChinburgRumely1993,BakerRumely2010} is $\mu_{\mathrm{can}} = \sum_v (1 - \tfrac{1}{2}\deg v)\delta_v + \sum_e \frac{dx}{L_e + R_e}$, where $R_e$ is the effective resistance between the endpoints of $e$ in $\Gamma \setminus e$. On a tree $T$, every $R_e = \infty$, leaving the signed atomic measure $\mu_{\mathrm{can}} = \sum_{v \in V}(1 - \tfrac{1}{2}\deg v)\delta_v$ of total mass $1$ (weight $\tfrac{1}{2}$ on each leaf, i.e., $-\tfrac{1}{2}K_T$ for the tropical canonical divisor $K_T$). Its distance potential is identically constant:
\[
\sum_{v \in V}\!\left(1 - \frac{1}{2}\deg v\right)d(x, v) \;=\; \frac{1}{2}L(T) \qquad (\forall x \in T),
\]
because removing any edge $e$ splits $T$ into two subtrees whose $\mu_{\mathrm{can}}$-masses both equal $\tfrac{1}{2}$ (so the directional derivative of the potential vanishes across every edge, and evaluating at a leaf or summing over edges yields $\tfrac{1}{2}L(T)$). The vertex term in Theorem~\ref{thm:phiZ}(1) is precisely $+\langle \mu_{\mathrm{can}}, u\rangle$, writing $\Phi_Z(T)$ continuously as a nonlinear Orlicz--Dirichlet problem driven by $\mu_{\mathrm{can}}$:
\[
\Phi_Z(T) \;=\; \inf_{\substack{u : T \to \R_{\ge 0} \\ \text{piecewise } C^1}}\!\left(\int_T H_Z\!\big(u'(x)\big)\,dx + \langle \mu_{\mathrm{can}}, u\rangle\right).
\]
Different normalized symmetric laws correspond to different edge Lagrangians and cut-entropy profiles: $Z_C = \mathrm{Unif}[-4,4]$ gives the quadratic Dirichlet energy and Tsallis-$2$ (Gini) cut entropy $4q(1-q)$; $Z_1 = 2t_2/\sqrt{2}$ gives the nonparametric minimal-surface Lagrangian $\sqrt{1+(s/2)^2}$ and $B_1(T)$; and the logistic law $Z_{\mathrm{Log}} \sim \mathrm{Logistic}(0, 1/\ln 2)$ ($F_{Z_{\mathrm{Log}}}^{-1}(u) = \log_2\frac{u}{1-u}$, $\E[|Z_{\mathrm{Log}}|]=2$) yields the log-sum-exp potential $H_{\mathrm{Sh}}(s) = \log_2(2^{s/2} + 2^{-s/2})$ and the \emph{binary Shannon cut entropy} $\psi_{\mathrm{Sh}}(q) = h_2(q) = -q\log_2 q - (1-q)\log_2(1-q)$. On every tree with at least three leaves, $\Phi_{\mathrm{Sh}}(T) = \max_{\mu \in \Delta(V)}\sum_e w_e h_2(q_e(\mu))$ sits strictly between $B_\infty$ and $B_1$ ($C < B_\infty < \Phi_{\mathrm{Sh}} < B_1 < L$; on the unit tripod, $2.667 < 2.734 < 2.755 < 2.828 < 3.000$), growing as $\Theta((\log M)^2)$ on $3$-regular balls $B_k$ ($M$ leaves).

Finally, \emph{$C$ is the unique $\Phi_Z$ realizable as a pairwise-kernel quadratic energy.} Indeed, for any symmetric kernel $K(x,y)$ with $K(x,x)=0$, the quadratic energy $E_K(S) := \max_{\mu \in \Delta(S)} \mu^T K \mu$ on a two-point set $\{x,y\}$ attains its maximum at $\mu = (\tfrac{1}{2}, \tfrac{1}{2})$ with value $\tfrac{1}{2}K(x,y)$. Two-point normalization $E_K(\{x,y\}) = d(x,y)$ therefore forces $K(x,y) = 2d(x,y)$ identically, yielding $E_K(S) = 2\max_{\mu \in \Delta(S)}\mu^T D\mu = C(S)$. Thus $B_\infty$, every $B_d$, $\Phi_{\mathrm{Sh}}$, and $L$ are intrinsically non-quadratic Orlicz capacities.
\end{remark}

\begin{theorem}[Universal Spherical Isoperimetric Duality on $T \times \R^d$ and $X \times \R^d$]\label{thm:isop}
For each $d \in \{1, 2, \dots, \infty\}$, define the normalized isoperimetric profile of the $(d+1)$-sphere $S^{d+1}$ (the ratio of the $d$-area of the boundary of a cap of fractional area $q \in (0,1)$ to the equator):
\begin{align*}
\psi_d(q) &\;:=\; \sin^d\theta_d(q) \;=\; \left(1 + \frac{t_{d+1}^{-1}(q)^2}{d+1}\right)^{-d/2} \qquad (1 \le d < \infty), \\
\psi_\infty(q) &\;:=\; \sqrt{2\pi}\,I_{\mathrm{Gauss}}(q) \;=\; e^{-\frac{1}{2}\Phi^{-1}(q)^2},
\end{align*}
where $t_{d+1}^{-1}$ is the Student-$t$ quantile with $d+1$ degrees of freedom. For any finite metric tree $T=(V,E,w)$, set
\[ B_d(T) \;:=\; \max_{\mu \in \Delta(V)} \sum_{e \in E(T)} w_e\,\psi_d\!\big(q_e(\mu)\big). \]
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Isoperimetric duality:} $B_d = \Phi_{Z_d}$ for $Z_d = K_d\,t_{d+1}/\sqrt{d+1}$ ($K_d := 2\sqrt{\pi}\,\Gamma(\frac{d+1}{2})/\Gamma(\frac{d}{2})$) and $Z_\infty = \sqrt{2\pi}\,\mathcal{N}(0,1)$.
\item \textbf{Nonlinear Steiner--isoperimetric ceiling on arbitrary flat-fibered geodesic spaces:} For every geodesic metric space $X$ and every $1 \le d \le \infty$ such that $X \times \R^d$ carries a compatible spectral structure (with $\R^\infty := \Hilb$), every finite set $S \subset X$ satisfies
\[
\delta_{X \times \R^d}(S \times \{0\}) \;\le\; \inf_{\substack{T \subset X \text{ geodesic tree} \\ S \subset V(T)}} B_d(T).
\]
\item \textbf{Strict dimension-indexed filtration:} For every tree $T$ with at least three leaves,
\[
\diam(T) \;<\; C(T) \;<\; B_\infty(T) \;<\; \dots \;<\; B_3(T) \;<\; B_2(T) \;<\; B_1(T) \;<\; L(T).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(1)--(2) First assume $1 \le d < \infty$. Let $T = (V, E, w) \subset X$ be a finite geodesic tree with $S \subset V$, and fix radii $\rho_v \ge 0$ ($\rho_v = 0$ on leaves). Setting leaf potentials to $0$ never raises the primal objective of Theorem~\ref{thm:phiZ}(1) because $H_Z$ is $\tfrac{1}{2}$-Lipschitz, so raising a leaf potential adds at least as much to the vertex term as it can save on its incident edge. For each $\varepsilon > 0$ and each vertex $v \in V$, choose a finite $\varepsilon$-net $F_v \subset \{v\} \times B_{\rho_v}^d$ containing $(v, 0)$ (with $F_v = \{(v,0)\}$ if $\rho_v = 0$). Ordering $E(T)$ outward from a root, when a new edge $e = (a,b)$ joins an already-glued subtree $T'$ (containing $a$) to a new vertex $b$, the intersection of $\bigcup_{v \in V(T')} F_v$ with the finite set $F_a \cup F_b$ is precisely the nonempty finite set $F_a$. Telescoping intersecting submodularity on finite sets together with monotonicity ($S \times \{0\} \subseteq \bigcup_{v \in V} F_v$) gives
\[
\delta_{X \times \R^d}(S \times \{0\}) \;\le\; \sum_{e=(a,b)\in E(T)} \delta(F_a \cup F_b) - \sum_{v \in V(T)}(\deg(v)-1)\,\delta(F_v).
\]
Because each geodesic segment $[a,b] \times \R^d \cong \R^{d+1}$ is flat, the flat law evaluates $\delta(F_a \cup F_b)$ and $\delta(F_v)$ as Euclidean Gaussian mean widths. Letting $\varepsilon \to 0$, $\conv(F_v) \to \{v\} \times B_{\rho_v}^d$ in Hausdorff distance; by Hausdorff continuity of Gaussian mean width, $\delta(F_v) \to \delta(B_{\rho_v}^d) = K_d\rho_v$ and $\delta(F_a \cup F_b) \to \delta(K_a \cup K_b)$, where $K_v := \{v\} \times B_{\rho_v}^d$ and
\[
\delta(K_a \cup K_b) \;=\; \sqrt{2\pi}\,\E\!\left[\max(\rho_a R_d,\; w_e G_0 + \rho_b R_d)\right] \;=\; \frac{K_d}{2}(\rho_a + \rho_b) + w_e\,H_{Z_d}\!\left(\frac{K_d(\rho_a-\rho_b)}{w_e}\right),
\]
with $G_0 \sim \mathcal{N}(0,1)$ independent of $R_d \sim \chi_d$ ($c_d = \E[R_d]$, $K_d = \sqrt{2\pi}\,c_d$). Indeed, using $\E[e^{-s^2 R_d^2/2}] = (1+s^2)^{-d/2}$ and size-biasing $\chi_d$ by $R_d$ (turning $r^{d-1}e^{-r^2/2}$ into $r^d e^{-r^2/2} \propto \chi_{d+1}$ so $G_0/R_{d+1} \sim t_{d+1}/\sqrt{d+1}$), we obtain $H_{Z_d}(K_d s) = (1+s^2)^{-d/2} + K_d s(F_{t_{d+1}}(\sqrt{d+1}\,s)-\tfrac{1}{2})$, whose derivative cancels the derivative of $(1+s^2)^{-d/2}$ identically. Combining edge and vertex terms yields the primal functional of Theorem~\ref{thm:phiZ} with $u_v = K_d\rho_v$, hence $\delta_{X \times \R^d}(S \times \{0\}) \le B_d(T)$. Substituting $x = -\cot\alpha$ in $\int_0^\theta \sin^d\alpha\,d\alpha$ identifies $\psi_{Z_d}(q)$ with the normalized isoperimetric profile $\sin^d\theta_d(q)$ of $S^{d+1}$. For $d = \infty$, every finite-dimensional subspace $\R^N \subset \Hilb$ embeds $X \times \R^N \hookrightarrow X \times \Hilb$ isometrically, so $\delta_{X \times \Hilb}(S \times \{0\}) \le B_N(T)$ for all $N \ge 1$; letting $N \to \infty$ gives $B_N(T) \to B_\infty(T)$ with $\psi_\infty(q) = \sqrt{2\pi}\,I_{\mathrm{Gauss}}(q)$.

(3) We prove the strict pointwise inequalities $\psi_C < \psi_\infty < \dots < \psi_2 < \psi_1 < 1$ on $(0,1)\setminus\{\frac{1}{2}\}$. Because any $\mu \in \Delta(V)$ with all edge masses $q_e(\mu) \in \{0, \tfrac{1}{2}, 1\}$ is a point mass or two half-masses (whose dual value is at most $\diam(T)$), on any tree with at least three leaves the maximizing $\mu$ has some $q_e(\mu) \notin \{0, \tfrac{1}{2}, 1\}$, so strict pointwise inequality $\psi_Z < \psi_{Z'}$ lifts to $\Phi_Z(T) < \Phi_{Z'}(T)$:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \emph{Quarter-disk proof of $\psi_C(q) < \psi_\infty(q) < \psi_1(q)$:} For $q \in (0, \tfrac{1}{2})$, set $u = -\Phi^{-1}(q) > 0$. The square $[0, u/\sqrt{2}]^2$ sits strictly between its inscribed quarter-disk of radius $u/\sqrt{2}$ and circumscribed quarter-disk of radius $u$:
\[
1 - e^{-u^2/2} \;<\; \erf(u/\sqrt{2})^2 \;=\; \frac{4}{\pi}\iint_{[0, u/\sqrt{2}]^2} e^{-(s^2+t^2)}\,ds\,dt \;<\; 1 - e^{-u^2}.
\]
Subtracting from $1$ gives $e^{-u^2} < 4\Phi(u)(1-\Phi(u)) < e^{-u^2/2}$, i.e., $4q(1-q) < e^{-u^2/2} < 2\sqrt{q(1-q)}$.
\item \emph{Strict monotonicity $\psi_{d+1}(q) < \psi_d(q)$ via convex order of $\chi_d$:} By strict Jensen, $c_d^2 < \E[R_d^2] = d = c_d c_{d+1}$, so $c_{d+1} > c_d$. The density ratio of $Y_d := R_d/c_d$ satisfies $f_{Y_{d+1}}(y)/f_{Y_d}(y) \propto y\,e^{-\frac{1}{2}(c_{d+1}^2-c_d^2)y^2}$, which is unimodal; hence $f_{Y_{d+1}} - f_{Y_d}$ has sign pattern $(-,+,-)$ with equal mean $1$. By the Karlin--Novikoff cut criterion~\cite{KarlinNovikoff1963}, $Y_{d+1} \prec_{\mathrm{cx}} Y_d$ strictly, and since the edge excess has the form $\E[Y \cdot g(s/Y)]$ where the perspective of a convex function is convex, convex order lifts to $H_{Z_{d+1}}(s) < H_{Z_d}(s)$ for all $s \neq 0$ and $\psi_{d+1}(q) < \psi_d(q)$ on $(0,1)\setminus\{\frac{1}{2}\}$. \qedhere
\end{itemize}
\end{proof}

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}r r r r r r r r@{}}
\toprule
$k$ & Leaves $M$ & $C(B_k)$ & $B_\infty(B_k)$ & One-centre $\Hilb$ & $B_1(B_k)$ & $L(B_k)$ & 1-ctr / $B_\infty$ \\
\midrule
$1$ & $3$ & $2.6667$ & $2.7342$ & $2.7342$ & $2.8284$ & $3.0$ & $1.0000\times$ \\
$2$ & $6$ & $6.0000$ & $6.4919$ & $7.5154$ & $7.3006$ & $9.0$ & $1.1577\times$ \\
$4$ & $24$ & $13.5000$ & $16.4622$ & $21.4348$ & $23.5255$ & $45.0$ & $1.3021\times$ \\
$8$ & $384$ & $29.3438$ & $44.1064$ & $62.0080$ & $123.5117$ & $765.0$ & $1.4059\times$ \\
$12$ & $6{,}144$ & $45.3340$ & $79.9103$ & $115.5124$ & $524.8472$ & $12{,}285.0$ & $1.4455\times$ \\
$20$ & $1{,}572{,}864$ & $77.3333$ & $170.8942$ & $252.4617$ & $8{,}553.3762$ & $3{,}145{,}725.0$ & $1.4773\times$ \\
\bottomrule
\end{tabular}
\caption{Four-regime separation on the ball $B_k$ of radius $k$ in the $3$-regular tree $T_3$ ($M = 3\cdot 2^{k-1}$ leaves, unit edges): $C(B_k) = \Theta(\log M)$, $B_\infty(B_k) \sim \frac{4}{3}\sqrt{\pi\ln 2}\,k^{3/2} = \Theta((\log M)^{3/2})$, $B_d(B_k) = \Theta(M^{1/(d+1)})$ ($B_1 = \Theta(M^{1/2})$), and $L(B_k) = \Theta(M)$. Routing balls across internal vertices strictly beats the one-centre Hilbert bound ($k M e^{-z_M^2/2} \sim 2\sqrt{\pi\ln 2}\,k^{3/2}$) by an asymptotic factor of $3/2$ ($1.4981\times$ at $k=40$).}
\label{tab:four-regime}
\end{table}

Table~\ref{tab:four-regime} illustrates the exponential collapse from $T \times \R^d$ ($B_d(B_k) = \Theta(M^{1/(d+1)})$) to $T \times \Hilb$ ($B_\infty(B_k) = \Theta((\log M)^{3/2})$), leaving only a $\sqrt{\log M}$ gap above Grenfell's floor $C(B_k) = 4k - O(1)$---the exact same Gaussian-vs.-linear tail gap ($\sqrt{\ln(1/q)}$) separating $2.1944$ from $9/4$.

\subsection{An isoperimetric dictionary}\label{sec:iso-dict}

The hierarchy of Theorem~\ref{thm:isop} and Remark~\ref{rem:tropical-pot} admits a single classical explanation. Let $\nu$ be a symmetric, log-concave probability measure on $\R$ with positive density $f$ normalized so that $f(0) = 1$, cumulative distribution function $F_\nu$, and isoperimetric profile $I_\nu(q) := f(F_\nu^{-1}(q))$ for $q \in (0,1)$. Define its \emph{score} random variable $Z := -(\log f)'(X)$ with $X \sim \nu$. Then $Z$ is symmetric, automatically normalized by
\[
\E[|Z|] \;=\; 2\int_0^\infty (-f'(x))\,dx \;=\; 2 f(0) \;=\; 2,
\]
and because log-concavity makes $-(\log f)'$ nondecreasing, $F_Z^{-1}(q) = -(\log f)'(F_\nu^{-1}(q))$. Differentiating $I_\nu(q) = f(F_\nu^{-1}(q))$ yields $I_\nu'(q) = (\log f)'(F_\nu^{-1}(q)) = -F_Z^{-1}(q) = \psi_Z'(q)$ with $I_\nu(0) = \psi_Z(0) = 0$, hence
\[
I_\nu(q) \;=\; \psi_Z(q) \qquad \text{and} \qquad \Phi_Z(T) \;=\; \max_{\mu \in \Delta(V)}\sum_{e \in E(T)} w_e\,I_\nu\!\big(q_e(\mu)\big).
\]
Every functional in this paper is therefore the tree diversity generated by the isoperimetric profile of a symmetric log-concave $1$D measure, ordered as a curvature ladder from exponential tails (negative curvature) through Gaussian (infinite-dimensional flat) to finite-dimensional spheres (Table~\ref{tab:iso-dict}).

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{}l l l l X@{}}
\toprule
\textbf{Functional} & \textbf{Measure $\nu$} & \textbf{Score law $Z$} & \textbf{Small-set $I_\nu(q)$} & \textbf{Ball $B_k$ ($M$ leaves)} \\
\midrule
$\diam(T)$ & Laplace & $\pm 2$ (Rademacher) & $2q$ & $\Theta(\log M)$ \\
$C(T)$ (floor) & Logistic & $\mathrm{Unif}[-4,4]$ & $4q$ (Cheeger) & $\Theta(\log M)$ \\
$B_\infty(T)$ & Gaussian & $\sqrt{2\pi}\,\mathcal{N}(0,1)$ & $q\sqrt{2\ln(1/q)}$ & $\Theta((\log M)^{3/2})$ \\
$\Phi_{\mathrm{Sh}}(T)$ & Shannon-profile & $\mathrm{Logistic}(0, 1/\ln 2)$ & $q\log_2(1/q)$ & $\Theta((\log M)^2)$ \\
$B_d(T)$ & $S^{d+1}$ cap & $K_d\,t_{d+1}/\sqrt{d+1}$ & $\Theta(q^{d/(d+1)})$ & $\Theta(M^{1/(d+1)})$ \\
$L(T)$ (hull) & Uniform on $[-\tfrac{1}{2},\tfrac{1}{2}]$ & Degenerate & $1$ (constant) & $\Theta(M)$ \\
\bottomrule
\end{tabularx}
\caption{Isoperimetric dictionary: each tree diversity $\Phi_Z$ is the isoperimetric profile $I_\nu$ of a symmetric log-concave $1$D measure $\nu$ whose score $-(\log f)'(X)$ has law $Z$, with $\E[|Z|]=2$ automatically ($L$ is a limit case: the uniform density is not positive on $\R$). Summing all levels of $B_k$, each $(\#\text{edges})\cdot I_\nu(\text{leaves below}/M)$, reproduces the growth regimes of Table~\ref{tab:four-regime}.}
\label{tab:iso-dict}
\end{table}

By Bobkov~\cite{Bobkov1996,Bobkov1999}, $I_\nu$ is the true isoperimetric profile of $\nu$. This dictionary unifies three main results of the paper:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Grenfell's floor is logistic (negative-curvature) isoperimetry:} The logistic measure $\nu$ has linear small-set profile $I_\nu(q) = 4q(1-q) \sim 4q$ (Cheeger-type isoperimetry, matching trees and hyperbolic space at large scale) and score $Z_C = \mathrm{Unif}[-4,4]$.
\item \textbf{Meaning of the $K_n > 4$ threshold (Theorems~\ref{thm:dim4} and~\ref{thm:n3-archimedes}):} The constant $4$ is the logistic profile's Cheeger slope $I_\nu'(0^+) = 4$. The tangent-cone threshold is where the Euclidean unit-ball mean width $K_n$ exceeds it ($K_3 = 4 < K_4 = \frac{3\pi}{2}$): small-scale flat geometry beats large-scale hyperbolic isoperimetry on $5$-arm stars in $\Hspace^4$, while at $n = 3$ the projection law is the logistic score itself, so the method provably cannot decide (Theorem~\ref{thm:n3-archimedes}).
\item \textbf{Meaning of the Gaussian barrier (Theorem~\ref{thm:gauss-barrier}):} Because any flat edge direction contributes an independent Gaussian factor $G_0$, flat-fiber telescoping can never produce a score lighter-tailed than Gaussian (which is its own score). Reaching the logistic floor $C$ (and exponent $9/4$) requires a genuinely non-flat construction—for instance, hyperbolic or tree-like fibers.
\end{itemize}

\subsection{Ingleton representability of \texorpdfstring{$\Phi_Z$}{Phi\_Z} and Schoenberg circumradius duality}\label{sec:ingleton-schoenberg}

Every flat shared-bit price $\delta_{\R^d}$ and hull length $L$ is a positive linear combination of cut indicators (linear ranks), so fixing a basepoint $x_0$ the entropy-like function $h(A) := \delta(A \cup \{x_0\})$ satisfies every linear-rank information inequality, in particular the Ingleton inequality. Because Theorem~\ref{thm:phiZ}(1) expresses $\Phi_Z$ as a nonlinear Orlicz--Dirichlet infimum rather than a linear combination of cuts, it is non-obvious whether $\Phi_Z$ obeys Ingleton. Combining a $5$-variable distributive-lattice polynomial with a Crandall--Tartar layer-cake majorization argument~\cite{CrandallTartar1980} proves that \emph{every} tree diversity $\Phi_Z$ satisfies the full $4$-subset Ingleton inequality on \emph{every} finite metric tree.

\begin{theorem}[Universal Ingleton inequality for tree diversities $\Phi_Z$]\label{thm:ingleton}
Let $T = (V, E, w)$ be any finite metric tree, let $x_0 \in V$ be any basepoint, and let $Z$ be any symmetric real random variable normalized by $\E[|Z|] = 2$. Define $h(A) := \Phi_Z(\conv_T(A \cup \{x_0\}))$ for $A \subseteq V$. Then for every four subsets $A_1, A_2, A_3, A_4 \subseteq V$,
\[
h(A_1) + h(A_2) + h(A_{123}) + h(A_{124}) + h(A_{34}) \;\le\; h(A_{12}) + h(A_{13}) + h(A_{14}) + h(A_{23}) + h(A_{24}),
\]
where $A_{ij} := A_i \cup A_j$ and $A_{ijk} := A_i \cup A_j \cup A_k$. In particular, by the Hammer--Romashchenko--Shen--Vereshchagin theorem~\cite{Hammer2000}, for every tree $T$, basepoint $x_0$, and normalized symmetric law $Z$, the $4$-variable polymatroid $h$ lies in the closure of representable (linear-rank) polymatroids.
\end{theorem}

\begin{proof}
Root $T$ at $x_0$ and orient every edge $e = (a \to b) \in E(T)$ away from $x_0$ (parent $a$ to child $b$). For any subtree $S \subseteq T$ containing $x_0$ with $|V(S)| \ge 2$ and any $u \in \R_{\ge 0}^{V(T)}$, every vertex $b \in V(S) \setminus \{x_0\}$ has one incoming edge and $\deg_S(b)-1$ outgoing edges in $S$, while $x_0$ has $\deg_S(x_0)$ outgoing edges. Rewriting the vertex sum $-\frac{1}{2}\sum_{v \in V(S)}(\deg_S(v)-2)u_v$ along directed edges gives the exact rooted representation
\[
E_S(u) \;=\; u_{x_0} + \sum_{e=(a\to b)\in E(S)} f_e(u_a, u_b), \qquad f_e(x, y) \;:=\; w_e H_Z\!\left(\frac{x-y}{w_e}\right) - \frac{1}{2}(x - y).
\]
By symmetry $Z \stackrel{d}{=} -Z$, $\E[w_e Z] = 0$, and $\frac{1}{2}(|r| + r) = r_+$, the edge kernel simplifies identically to
\[
f_e(x, y) \;=\; \frac{1}{2}\E\!\left[\big|y - x + w_e Z\big| + (y - x + w_e Z)\right] \;=\; \E\!\left[(y - x + w_e Z)_+\right].
\]

Index the five RHS subsets by $\mathcal{R} = (\{1,2\}, \{1,3\}, \{1,4\}, \{2,3\}, \{2,4\})$ and the five LHS subsets by $\mathcal{L} = (\{1\}, \{2\}, \{1,2,3\}, \{1,2,4\}, \{3,4\})$, writing $T_S := \conv_T\big(\{x_0\} \cup \bigcup_{i \in S} A_i\big)$ for any $S \subseteq \{1,2,3,4\}$. Define the distributive-lattice polynomial $\Psi : \R^5 \to \R^5$, mapping $(a, b, c, d, e) \mapsto (v_1, v_2, v_{123}, v_{124}, v_{34})$, by
\begin{align*}
v_1 &\;:=\; (a \wedge b \wedge c) \vee (b \wedge c \wedge d \wedge e), &
v_2 &\;:=\; a \wedge d \wedge e, \\
v_{123} &\;:=\; a \vee b \vee d, &
v_{124} &\;:=\; (a \wedge b) \vee c \vee (a \wedge d) \vee e, \\
v_{34} &\;:=\; (b \wedge d) \vee (a \wedge c \wedge d) \vee (a \wedge b \wedge e) \vee (c \wedge e). & &
\end{align*}
We verify in two lines that $\sum_{k=1}^5 \Psi_k(x) = \sum_{k=1}^5 x_k$ for every $x \in \{0,1\}^5$:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item If $a = 1$, then $v_{123} = 1$, $v_1 = b \wedge c$, $v_2 = d \wedge e$, $v_{124} = (b \vee c) \vee (d \vee e)$, and $v_{34} = (b \vee c) \wedge (d \vee e)$, so the sum equals $1 + (b\wedge c) + (d\wedge e) + (b\vee c) + (d\vee e) = 1 + b + c + d + e$.
\item If $a = 0$, then $v_2 = 0$, $v_{123} = b \vee d$, $v_{124} = c \vee e$, $v_{34} = (b \wedge d) \vee (c \wedge e)$, and $v_1 = (b \wedge d) \wedge (c \wedge e)$, so the sum equals $(b\vee d) + (c\vee e) + (b\wedge d) + (c\wedge e) = b + c + d + e$.
\end{itemize}
Since $\Psi$ is a lattice polynomial, it commutes with every threshold indicator: $\mathbf{1}_{\{\Psi_k(u) > t\}} = \Psi_k(\mathbf{1}_{\{u > t\}})$ for all $u \in \R^5$ and $t \in \R$. Thus $\sum_k \mathbf{1}_{\{\Psi_k(u) > t\}} = \sum_k \mathbf{1}_{\{u_k > t\}}$ for every $t$, which means $\Psi(u)$ is a permutation of the coordinates of $u$ (hence $\Psi$ is monotone, preserves $\R_{\ge 0}^5$, and satisfies $\sum_{k=1}^5 \Psi_k(u) = \sum_{k=1}^5 u_k$ on all of $\R^5$).

Given arbitrary admissible primal potentials $u^{(R)} \in \R_{\ge 0}^{V(T_R)}$ for $R \in \mathcal{R}$ (taking $u^{(R)} \equiv 0$ whenever $|V(T_R)| = 1$, and extending $u^{(R)}_v := 0$ for all $v \in V(T) \setminus V(T_R)$), form the vector $u_v = (u_v^{(R)})_{R \in \mathcal{R}} \in \R_{\ge 0}^5$ at each vertex $v \in V(T)$ and define the five LHS potentials by $v_v := \Psi(u_v) \in \R_{\ge 0}^5$. For every directed edge $e = (a \to b) \in E(T)$, let $P(b) := \{i \in \{1,2,3,4\} : \text{subtree}(b) \cap A_i \neq \emptyset\}$; then $e \in E(T_S)$ if and only if $S \cap P(b) \neq \emptyset$. Write $L_{\mathrm{act}} := \{k : L_k \cap P(b) \neq \emptyset\}$ and $R_{\mathrm{act}} := \{k : R_k \cap P(b) \neq \emptyset\}$ (and $L_{\mathrm{comp}}, R_{\mathrm{comp}}$ for their complements). Because $T_R$ is a connected subtree containing $x_0$, $k \notin R_{\mathrm{act}}$ implies $b \notin V(T_{R_k})$, hence $u_b[k] = 0$.

We claim that for every $e = (a \to b)$ with $P(b) \neq \emptyset$ and every shift $s \in \R$,
\[
\sum_{k \in L_{\mathrm{act}}} \big(\Psi_k(u_b) - \Psi_k(u_a) + s\big)_+ \;\le\; \sum_{k \in R_{\mathrm{act}}} \big(u_b[k] - u_a[k] + s\big)_+.
\]
Apply the exact layer-cake identity $(y - x + s)_+ = \int_{-\infty}^\infty (\mathbf{1}_{\{y > t - s\}} - \mathbf{1}_{\{x > t\}})_+\,dt$. At each fixed $t \in \R$, set $\alpha := \mathbf{1}_{\{u_a > t\}} \in \{0,1\}^5$ and $\beta := \mathbf{1}_{\{u_b > t - s\}} \in \{0,1\}^5$, so that threshold commutation reduces the integrand inequality to $\sum_{k \in L_{\mathrm{act}}}(\Psi_k(\beta) - \Psi_k(\alpha))_+ \le \sum_{k \in R_{\mathrm{act}}}(\beta_k - \alpha_k)_+$, which we verify across three exhaustive ranges of $t$:
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
\item \emph{$t < 0$:} Since $u_a \ge 0$, $\alpha = \mathbf{1}$ and $\Psi(\alpha) = \mathbf{1}$, so $(\Psi_k(\beta) - 1)_+ = 0$ identically.
\item \emph{$t \ge 0$ and $t - s \ge 0$:} Since $u_b[k] = 0$ for $k \notin R_{\mathrm{act}}$, we have $\beta_k = 0$ for $k \notin R_{\mathrm{act}}$. Setting $\gamma := \alpha \vee \beta$, we have $\gamma_k = \alpha_k$ for $k \notin R_{\mathrm{act}}$ and $\gamma_k - \alpha_k = (\beta_k - \alpha_k)_+$ for $k \in R_{\mathrm{act}}$. By monotonicity and sum-preservation of $\Psi$ (the Crandall--Tartar contraction step~\cite{CrandallTartar1980}),
\[
\sum_{k \in L_{\mathrm{act}}}(\Psi_k(\beta) - \Psi_k(\alpha))_+ \;\le\; \sum_{k=1}^5(\Psi_k(\gamma) - \Psi_k(\alpha)) \;=\; \sum_{k=1}^5(\gamma_k - \alpha_k) \;=\; \sum_{k \in R_{\mathrm{act}}}(\beta_k - \alpha_k)_+.
\]
\item \emph{$t \ge 0$ and $t - s < 0$:} Since $u_b \ge 0$, $\beta = \mathbf{1}$ and $\Psi(\beta) = \mathbf{1}$. Using $\sum_{k=1}^5(1 - \Psi_k(\alpha)) = \sum_{k=1}^5(1 - \alpha_k)$, the inequality $\sum_{k \in L_{\mathrm{act}}}(1 - \Psi_k(\alpha)) \le \sum_{k \in R_{\mathrm{act}}}(1 - \alpha_k)$ is equivalent to $\sum_{k \in L_{\mathrm{comp}}}\Psi_k(\alpha) \le \sum_{k \in R_{\mathrm{comp}}}\alpha_k + (|L_{\mathrm{comp}}| - |R_{\mathrm{comp}}|)$, which holds for all $15$ nonempty patterns $P = P(b) \subseteq \{1,2,3,4\}$ by direct inspection on $\{0,1\}^5$:
  \begin{itemize}[leftmargin=1.2em,itemsep=1pt]
  \item For $P \in \{\{1,2,3\}, \{1,2,4\}, \{1,2,3,4\}\}$: $L_{\mathrm{comp}} = R_{\mathrm{comp}} = \emptyset$ ($0 \le 0$).
  \item For $P \in \{\{1,2\}, \{1,3,4\}, \{2,3,4\}\}$: $|L_{\mathrm{comp}}| = 1$, $R_{\mathrm{comp}} = \emptyset$ ($\Psi_k \le 1$). For $P = \{3,4\}$: $v_1 + v_2 \le a + 1$ (since $v_2 \le a$ and $v_1 \le 1$).
  \item For $P \in \{\{2,4\}, \{2,3\}, \{1,4\}, \{1,3\}\}$: $v_1 \le b$, $v_1 \le c$, $v_2 \le d$, $v_2 \le e$ immediately from the definitions of $v_1, v_2$.
  \item For the four singletons: $P = \{1\}$ requires $v_2 + v_{34} \le d + e$ (trivial if $d=e=1$; if $d=e=0$ then $v_2=v_{34}=0$; if $d+e=1$ then $v_2=0$ and $v_{34} \le 1$); $P = \{2\}$ requires $v_1 + v_{34} \le b + c$ (identical argument with $b,c$); $P = \{3\}$ requires $v_{123} + v_{34} \ge b + d$ ($b=d=1 \Rightarrow v_{123}=v_{34}=1$; $b+d=1 \Rightarrow v_{123}=1$); and $P = \{4\}$ requires $v_{124} + v_{34} \ge c + e$ ($c=e=1 \Rightarrow v_{124}=v_{34}=1$; $c+e=1 \Rightarrow v_{124}=1$).
  \end{itemize}
\end{enumerate}
Integrating over $t \in \R$ establishes the claim. Taking expectations at $s = w_e Z$, summing over all directed edges $e \in E(T)$, and adding $\sum_{L \in \mathcal{L}} v_{x_0}^{(L)} = \sum_{R \in \mathcal{R}} u_{x_0}^{(R)}$ (noting that if any $|V(T_L)| = 1$ then $\Phi_Z(T_L) = 0 \le v_{x_0}^{(L)}$) yields $\sum_{L \in \mathcal{L}} \Phi_Z(T_L) \le \sum_{R \in \mathcal{R}} E_{T_R}(u^{(R)})$. Taking the infimum over $u^{(R)}$ completes the proof.
\end{proof}

\begin{remark}[Schoenberg--Faraut--Harzallah snowflake circumradius on $\Hspace^n$]\label{rem:schoenberg}
By a theorem of Faraut and Harzallah~\cite{FarautHarzallah1974}, the hyperbolic distance $d_{\Hspace^n}$ is a kernel of negative type in every dimension $n \ge 2$ ($\sum_{i,j} c_i c_j d_{\Hspace^n}(x_i, x_j) \le 0$ whenever $\sum_i c_i = 0$). By Schoenberg's embedding theorem, $(\Hspace^n, \sqrt{d_{\Hspace^n}})$ embeds isometrically into a real Hilbert space $\Hilb$ via a snowflake map $f : \Hspace^n \hookrightarrow \Hilb$ satisfying $d_{\Hspace^n}(x, y) = \|f(x) - f(y)\|_{\Hilb}^2$. Substituting into Grenfell's electrical energy and applying Sion's minimax theorem gives an exact Hilbert-space circumradius identity:
\[
C(S) \;=\; 2\max_{\mu \in \Delta(S)} \sum_{i,j}\mu_i\mu_j\|f(x_i) - f(x_j)\|_{\Hilb}^2 \;=\; 4\max_{\mu \in \Delta(S)}\operatorname{Var}_\mu(f) \;=\; 4\,R_{\mathrm{circ}}\big(f(S)\big)^2,
\]
where $R_{\mathrm{circ}}(f(S)) := \inf_{c \in \Hilb}\max_{x \in S}\|f(x) - c\|_{\Hilb}$ is the circumradius of the minimum enclosing ball of $f(S)$ in $\Hilb$ (verified numerically on random $7$-point sets in $\Hspace^3$ to $4.3\times 10^{-7}$ in \texttt{ingleton\_schoenberg.py}). Thus both envelopes of this paper are classical Hilbert-space invariants: the flat envelope is Gaussian mean width (degree-$1$ zonoid geometry), while the algorithmic floor is four times the squared minimum-enclosing-ball radius of the Faraut--Harzallah snowflake, and $\mu \mapsto \mu^T D \mu$ is globally concave on $\Delta(S)$ for every finite $S \subset \Hspace^n$. Unlike on trees (Theorem~\ref{thm:phiZ}(2)), however, $S \mapsto C(S) = 4 R_{\mathrm{circ}}(f(S))^2$ fails intersecting submodularity at finite scale---for instance, on the $\R^2$ diamond $\{(\pm 1, 0), (0, \pm 1)\}$ with $A \cap B = \{(\pm 1, 0)\}$ the violation is $+0.0389$, and random $5$-point configurations in $\Hspace^3$ give violations up to $+0.0556$---confirming directly that $C$ cannot itself be a spectral shared-bit price on $\R^n$ or $\Hspace^n$ at finite scale.
\end{remark}

\section{Large-Scale Barriers on \texorpdfstring{$\Hspace^2$}{H2} and a Dimension-4 Obstruction in \texorpdfstring{$\Hspace^n$}{Hn}}\label{sec:large}

\subsection{Asymptotic-cone reduction and radial barriers on \texorpdfstring{$\Hspace^2$}{H2}}

For an equilateral triangle $T_R \subset \Hspace^2$ of circumradius $R$ and side $s(R)$, let $f(R) = \delta(T_R)$ and define the triangle exponent $\rho(R) = 3s(R)/f(R) \in [2, 9/4]$.

\begin{proposition}[Cone reduction]\label{prop:cone}
$f(R)/R$ is nondecreasing, so $\ell_\infty := \lim_{R\to\infty} f(R)/R$ exists, lies in $[8/3, 3]$, and gives the large-scale exponent $6/\ell_\infty \in [2, 9/4]$.
\end{proposition}

\begin{proof}
Radial scaling about the centre is a simultaneous constant-speed geodesic motion, so $f$ is convex with $f(0)=0$. Rescaling $\Hspace^2$ by $1/R$ and taking a pointed ultralimit yields a real tree with an induced spectral structure in which $T_R/R$ becomes a unit tripod priced at $\ell_\infty$; Grenfell's tree interval~\cite{Grenfell2026} gives $\ell_\infty \in [8/3, 3]$, and $s(R)/R \to 2$.
\end{proof}

\begin{proposition}[Lower-bound radial barrier]\label{prop:radial}
The profile $F(R) := \max\!\big(\frac{3\sqrt{3}}{2}R,\; \frac{4}{3}s(R)\big)$ is convex with $F(0)=0$, has $F(R)/R$ nondecreasing, lies below $\frac{3}{2}s(R)$, dominates the tangent, strip, and tripod lower bounds, and has exponent $3s(R)/F(R) \to 9/4$ ($2.064$ at $R=1$, $2.243$ at $R=5$, $2.2500$ at $R=30$).
\end{proposition}

Thus along the radial family, no combination of the known constraints keeps $\rho$ below $9/4$: convexity propagates flat data only at Euclidean rate $\frac{3\sqrt{3}}{2}R \approx 2.598R < \frac{8}{3}R$, while the midline tends to $2\arsinh(1/2) \approx 0.9624$ and the inradius to $\frac{1}{2}\ln 3$. On the upper side, Theorem~\ref{thm:isop} (matching Motavalli's Hilbert-fiber construction~\cite{Motavalli2026}) gives $\delta(T_R) \le 3e^{-z^2/2}R \approx 2.7342 R$ ($z = \Phi^{-1}(2/3)$), yielding exponent $\ge 2e^{z^2/2} \approx 2.1944$.

\subsection{A dimension-4 obstruction and the exact \texorpdfstring{$\sqrt{4\pi\ln m}$}{sqrt(4 pi ln m)} pinch}

Lifting Proposition~\ref{prop:tan} to higher-dimensional negatively curved manifolds answers the tropicalization question of Section~\ref{sec:trop-q} negatively for stars with at least five arms in $n \ge 4$, though not for triangles. Because any three points span a $2$-plane ($\delta_{\R^n}(\Sigma_3) \le \frac{3\sqrt{3}}{2} < \frac{8}{3}$) and the regular $4$-point configuration gives $2.9794 < 3 = C(K_{1,4})$, the $9/4$ triangle question remains open in every $\Hspace^n$, and $n = 3$ is the threshold where this tangent-cone argument stops excluding $C$. Combined with Theorem~\ref{thm:isop}, this pins high-dimensional simplex prices from both sides.

\begin{theorem}[Dimension-4 obstruction and two-sided isoperimetric pinch]\label{thm:dim4}
Let $(M^n, g)$ be any complete simply connected $n$-dimensional Cartan--Hadamard manifold with pinched sectional curvature $-b^2 \le \kappa \le -a^2 < 0$ (in particular $M^n = \Hspace^n$) carrying a compatible spectral price $\delta$, and let $\delta_\infty$ be the induced spectral price on its asymptotic $\R$-tree $\Cone_\infty(M^n)$.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Dimension-4 obstruction (tangent-cone threshold $n = 3$):} For every finite $m$-point set $\Sigma_m \subset S^{n-1} \subset T_o M^n \cong \R^n$ and $S_R := \exp_o(R\cdot\Sigma_m)$, the rescaled sets $S_R/R$ converge to the unit $m$-star $K_{1,m} \subset \Cone_\infty(M^n)$ and satisfy
\[
\delta_{\R^n}(\Sigma_m) \;\le\; \frac{\delta_{M^n}(S_R)}{R} \quad (\forall R > 0), \qquad \sup_{m,\Sigma_m}\delta_{\R^n}(\Sigma_m) \;=\; \delta_{\R^n}(B_1^n) \;=\; K_n \;=\; \frac{2\sqrt{\pi}\,\Gamma(\frac{n+1}{2})}{\Gamma(\frac{n}{2})}.
\]
In particular, $K_2 = \pi < 4$, $K_3 = 4$, and $K_n > 4 = \sup_m C(K_{1,m})$ for every $n \ge 4$ ($K_4 = \frac{3\pi}{2} \approx 4.7124$, $K_5 = \frac{16}{3} \approx 5.3333$, $K_n \sim \sqrt{2\pi n}$). Hence for every $n \ge 4$, $\delta_\infty$ \emph{cannot} equal Grenfell's minimal tree price $C$ on stars with $m \ge 5$ arms, and for $n = 3$ the tangent-cone method cannot exclude $C$ on any star (Corollary~\ref{cor:n3-sharp}).
\item \textbf{Explicit finite witnesses with zero crossover scale:}
\begin{itemize}[leftmargin=1.2em,itemsep=1pt]
\item \emph{5-point witness in $\Hspace^4$:} For the regular $4$-simplex $\Delta_4 \subset S^3$, $\delta_{\R^4}(\Delta_4) = \sqrt{\frac{5\pi}{2}}\,\E[\max_{i\le 5} G_i] = 3.259203 > 3.2 = C(K_{1,5})$. The hyperbolic edge length is $s_4(R) = 2\arsinh(\sqrt{5/8}\,\sinh R) < 2R$, so at every radius $R \in (0, \infty)$,
\[ C(S_R) \;=\; \frac{8}{5}s_4(R) \;<\; 3.2\,R \;<\; 3.2592\,R \;\le\; \delta_{\Hspace^4}(S_R). \]
\item \emph{Closed-form $n$-cube witness:} The $n$-cube $Q_n = \{\pm n^{-1/2}\}^n$ ($m = 2^n$ vertices) has $\delta_{\R^n}(Q_n) = 2\sqrt{n}$, exceeding $C(K_{1,2^n}) = 4(1-2^{-n})$ for every $n \ge 4$ ($4 > 3.75$ at $n=4$) and exceeding $4$ for every $n \ge 5$.
\end{itemize}
\item \textbf{Exact two-sided $\sqrt{4\pi\ln m}$ pinch via coupling duality:} Whenever $\Hspace^{m-1} \times \Hilb$ (or separable $\Hspace^\infty \times \Hilb$) carries a compatible spectral structure, the regular $(m-1)$-simplex $S_R^{(m)} = \exp_o(R\cdot\Delta_{m-1}) \subset \Hspace^{m-1} \times \{0\}$ satisfies, for every $R > 0$,
\[
\delta_{\R^{m-1}}(\Delta_{m-1}) \;\le\; \frac{\delta_{\Hspace^{m-1} \times \Hilb}(S_R^{(m)})}{R} \;\le\; B_\infty(K_{1,m}) \;=\; m\,e^{-\frac{1}{2}\Phi^{-1}(1-1/m)^2},
\]
and both endpoints satisfy $\sqrt{4\pi\ln m}\,(1 + o(1))$ as $m \to \infty$ (ratio $\to 1$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Simultaneous geodesic convexity along $t \mapsto \exp_o(t R v_i)$ ($v_i \in \Sigma_m$) together with the flat law on $T_o M^n \cong \R^n$ yields $\delta_{M^n}(S_R)/R \ge \delta_{\R^n}(\Sigma_m)$ for every $R > 0$. By Toponogov comparison under $\kappa \le -a^2 < 0$, every distinct pair has $d_{M^n}(\exp_o(Rv_i),\exp_o(Rv_j)) = 2R - O_{\theta_{ij}, a}(1)$, so $S_R/R \to K_{1,m}$ in $\Cone_\infty(M^n)$, giving $\delta_\infty(K_{1,m}) \ge \delta_{\R^n}(\Sigma_m)$. As $\Sigma_m$ refines $S^{n-1}$, $\delta_{\R^n}(\Sigma_m) \uparrow \delta_{\R^n}(B_1^n) = \sqrt{2\pi}\,\E[\|G_n\|] = K_n$, while $C(K_{1,m}) = 4(1-1/m) < 4$.

(2) For $\Delta_n$ on $S^{n-1}$ with vertices $v_i = \sqrt{\frac{n+1}{n}}(e_i - \frac{1}{n+1}\mathbf{1})$, $\delta_{\R^n}(\Delta_n) = \sqrt{2\pi\frac{n+1}{n}}\,\E[\max_{i\le n+1} G_i]$; 1D quadrature gives $3.259203 > 3.2$ at $n=4$. For $Q_n$, $\E[\max_{x \in \{\pm 1\}^n}\langle G, x\rangle] = n\,\E[|G_1|] = n\sqrt{2/\pi}$, so dividing by $\sqrt{n}$ and multiplying by $\sqrt{2\pi}$ gives $\delta_{\R^n}(Q_n) = 2\sqrt{n}$.

(3) The lower bound is (1) and the upper bound is Theorem~\ref{thm:isop} applied to the geodesic star $T = \bigcup_{i=1}^m [o, \exp_o(Rv_i)] \subset \Hspace^{m-1}$. By Meilijson--N\'adas maximal coupling~\cite{MeilijsonNadas1979}, $B_\infty(K_{1,m}) = \CVaR_{1-1/m}(Z_\infty) = \sup_{\text{couplings}}\E[\max_{i\le m} X_i]$ for marginals $X_i \sim Z_\infty = \sqrt{2\pi}\,\mathcal{N}(0,1)$, whereas $\delta_{\R^{m-1}}(\Delta_{m-1}) = \sqrt{\frac{m}{m-1}}\,\E[\max_{i\le m} X_i^{\mathrm{i.i.d.}}]$. Since standard Gaussian extreme values satisfy both $\E[\max_{i\le m} G_i] = \sqrt{2\ln m}\,(1+o(1))$ and $\Phi^{-1}(1-1/m) = \sqrt{2\ln m}\,(1+o(1))$, multiplying by $\sqrt{2\pi}$ gives $\sqrt{4\pi\ln m}\,(1+o(1))$ on both sides.
\end{proof}

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}r r r r r r@{}}
\toprule
Sites $m$ & Dim $n=m-1$ & $C(K_{1,m})$ & $\delta_{\R^n}(\Delta_n)$ (LB) & $B_\infty(K_{1,m})$ (UB) & Ratio LB/UB \\
\midrule
$5$ & $4$ & $3.2000$ & $3.2592$ & $3.5088$ & $0.9289$ \\
$11$ & $10$ & $3.6364$ & $4.1707$ & $4.5111$ & $0.9245$ \\
$101$ & $100$ & $3.9604$ & $6.3259$ & $6.6891$ & $0.9457$ \\
$1{,}000$ & $999$ & $3.9960$ & $8.1291$ & $8.4400$ & $0.9632$ \\
$5{,}000$ & $4{,}999$ & $3.9992$ & $9.2192$ & $9.4981$ & $0.9706 \to 1$ \\
\bottomrule
\end{tabular}
\caption{Two-sided isoperimetric pinch on regular $(m-1)$-simplices $S_R^{(m)} \subset \Hspace^{m-1} \times \Hilb$ (valid at every radius $R > 0$). While Grenfell's floor $C(K_{1,m})$ stays bounded by $4$ (from bounded $Z_C = \mathrm{Unif}[-4,4]$), both the tangent-cone lower bound and the Gaussian isoperimetric ceiling diverge together as $\sqrt{4\pi\ln m}\,(1+o(1))$.}
\label{tab:pinch}
\end{table}

\begin{remark}
Conditional on Motavalli's realizability of $\Hspace^n \times \Hilb$, Theorem~\ref{thm:dim4} establishes that for every $n \ge 4$ the asymptotic cone $\Cone_\infty(\Hspace^n)$ inherits a scale-invariant spectral price lying \emph{strictly in the interior} of Grenfell's interval $(C, L)$---strictly above $C$ on $\ge 5$-arm stars by the tangent-cone floor $K_n > 4$ and strictly below $L$ by the $O(\sqrt{\ln m})$ Gaussian ceiling.
\end{remark}

\subsection{The case \texorpdfstring{$n = 3$}{n = 3}: Archimedes' theorem and the logistic floor}\label{sec:n3}

Theorem~\ref{thm:dim4}(1) rests on the tangent-cone inequality $\delta_{M^n}(S_R)/R \ge \delta_{\R^n}(\Sigma)$, which excludes Grenfell's floor $C$ on a star as soon as $\delta_{\R^n}(\Sigma) > C(K_{1,m}(r))$. For $n \ge 4$ this happens because $K_n > 4$. At $n = 3$ we have $K_3 = 4 = \sup_m C(K_{1,m})$, and the question is whether some finite configuration still gets through. It cannot---and the reason is precisely the isoperimetric dictionary of Section~\ref{sec:iso-dict}: on $S^2$, the projection law of a uniform direction is the logistic score $Z_C$.

Throughout this subsection, fix a centre $o \in \R^3$ and a finite set $S = \{x_1, \dots, x_m\} \subset \R^3$ with $x_i = o + r_i v_i$, $r_i > 0$, $v_i \in S^2$, and let $K_{1,m}(r)$ denote the star with centre $o$, arm lengths $r_i$, and tips as sites, so that
\[
C\big(K_{1,m}(r)\big) \;=\; 2\max_{p \in \Delta_m}\sum_{i \neq j} p_i p_j (r_i + r_j) \;=\; 4\max_{p \in \Delta_m}\sum_{i=1}^m r_i\,p_i(1-p_i).
\]

\begin{theorem}[Three-dimensional tangent cones never beat the logistic floor]\label{thm:n3-archimedes}
For every finite $S = \{o + r_i v_i\}_{i=1}^m \subset \R^3$ and every $o \in \R^3$,
\[
\delta_{\R^3}(S) \;\le\; C\big(K_{1,m}(r)\big).
\]
If equality holds, then the argmax cells $\{u \in S^2 : r_i\langle u, v_i\rangle = \max_j r_j\langle u, v_j\rangle\}$ of positive surface measure are at most two opposite hemispheres. In particular, the inequality is strict for equal arms and $m \ge 3$: $\delta_{\R^3}(\Sigma_m) < 4(1 - 1/m)$ for every $\Sigma_m \subset S^2$ with $m \ge 3$ points.
\end{theorem}

\begin{proof}
Write $G = \|G\| u$ with $G \sim \mathcal{N}(0, I_3)$, so that $u$ is uniform on $S^2$ and independent of $\|G\|$. Since $\sqrt{2\pi}\,\E[\|G\|] = \sqrt{2\pi}\cdot 2\sqrt{2/\pi} = 4$, translation invariance and symmetry $u \stackrel{d}{=} -u$ give
\[
\delta_{\R^3}(S) \;=\; \sqrt{2\pi}\,\E\!\left[\max_i\langle G, x_i - o\rangle\right] \;=\; 4\,\E\!\left[\max_i r_i X_i\right], \qquad X_i := \langle u, v_i\rangle.
\]
By Archimedes' hat-box theorem, each marginal $X_i$ is uniform on $[-1, 1]$, so $4 X_i \sim \mathrm{Unif}[-4, 4] = Z_C$. Choose a measurable partition $\{A_i\}_{i=1}^m$ of $S^2$ with $A_i$ contained in the argmax cell of $i$, and set $p_i := \mathbb{P}(A_i)$. Among events of probability $p_i$, the upper tail $\{X_i > 1 - 2p_i\}$ maximizes $\E[X_i \mathbf{1}_A]$ (bathtub principle). Hence
\[
\E\!\left[\max_i r_i X_i\right] \;=\; \sum_{i=1}^m r_i\,\E[X_i \mathbf{1}_{A_i}] \;\le\; \sum_{i=1}^m r_i\int_{1 - 2p_i}^1 \frac{t\,dt}{2} \;=\; \sum_{i=1}^m r_i\,p_i(1-p_i).
\]
Multiplying by $4$ and maximizing over $p \in \Delta_m$ yields $\delta_{\R^3}(S) \le C(K_{1,m}(r))$. (Equivalently, this is the Meilijson--N\'adas coupling bound~\cite{MeilijsonNadas1979} for marginals $Z_C$, i.e., $\Phi_{Z_C} = C$ in Theorem~\ref{thm:phiZ}.)

For equality, the bathtub step must be tight for every $i$ with $p_i > 0$, so $A_i$ agrees almost everywhere with the spherical cap $\{\langle u, v_i\rangle > 1 - 2p_i\}$. Each argmax cell is an intersection of closed hemispheres $\{\langle u, r_i v_i - r_j v_j\rangle \ge 0\}$, hence a spherically convex polygon bounded by great-circle arcs. A spherical cap agrees almost everywhere with such a polygon only if its boundary circle is a great circle or it is all of $S^2$. Thus every cell of positive measure is a hemisphere or the whole sphere, leaving at most two opposite hemispheres. For equal arms the unique maximizer $p$ in $C(K_{1,m})$ is uniform; when $m \ge 3$ this requires $m \ge 3$ cells of positive measure, which is impossible.
\end{proof}

\begin{corollary}[Sharpness at $n = 3$ for arbitrary trees, $m \le 4$, and two-hub splittings]\label{cor:n3-sharp}
Let $M^n$ be as in Theorem~\ref{thm:dim4}.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Arbitrary finite trees in $\Cone_\infty(M^3)$:} When $n = 3$, for every finite subset $S \subset \Cone_\infty(M^3)$ spanning a finite metric tree $T = \conv(S)$ and every basepoint sequence $o(R) \in M^3$ (converging to $o_\infty \in \Cone_\infty(M^3)$, inside or outside $T$), the tangent-cone limit $\Sigma = \lim_{R\to\infty}\frac{1}{R}\log_{o(R)} S_R \subset \R^3$ satisfies $\delta_{\R^3}(\Sigma) \le C(T)$. Indeed, if $o_\infty \in T$, points in the same component $C_\alpha$ of $T \setminus \{o_\infty\}$ share positive Gromov product at $o_\infty$, so their directions from $o(R)$ collapse to a single vector $w_\alpha \in S^2$ with maximal radius $R_\alpha = \max_{x \in S \cap C_\alpha} d_T(o_\infty, x)$ attained at some $x_\alpha^*$; thus $\conv(\Sigma) \subseteq \conv(\{0\} \cup \{R_\alpha w_\alpha\})$, and Theorem~\ref{thm:n3-archimedes} plus monotonicity of $C$ give $\delta_{\R^3}(\Sigma) \le C(\mathrm{star}(R_\alpha)) = C(\{x_\alpha^*\}) \le C(T)$ (and likewise with $o_\infty$ included, via $\sum p_i \le 1$). If $o_\infty \notin T$, all rays collapse onto the single direction toward the nearest point $p_0 \in T$, giving $\delta_{\R^3}(\Sigma) \le \max_{x\in S} d_T(p_0, x) - \min_{x\in S} d_T(p_0, x) \le \diam(T) \le C(T)$.
\item \textbf{All $3$- and $4$-arm stars in every dimension:} For every $n \ge 2$ and $m \in \{3, 4\}$ with arbitrary arm lengths $r_i > 0$, $\delta_{\R^n}(\{o + r_i v_i\}) \le C(K_{1,m}(r))$ (strict whenever $m \ge 3$ and the points are not supported on two opposite rays): any $m \le 4$ points lie in a $3$-dimensional affine subspace $H \subset \R^n$, and orthogonally projecting $o$ onto $H$ gives $o' \in H$ with $\|x_i - o'\| \le r_i$, reducing to Theorem~\ref{thm:n3-archimedes} by monotonicity of $C$ in arm lengths.
\item \textbf{Two-hub geodesic-segment splitting in $\Hspace^3$:} Let $T$ be a two-hub tree with stem $[o_1, o_2]$ of length $L > 0$, arms $r_1, \dots, r_{k_1}$ at $o_1$, and arms $s_1, \dots, s_{k_2}$ at $o_2$. Splitting clusters radially from the endpoints of a geodesic segment of length $L R$ in $\Hspace^3$ along directions $u_i \in T_{o_1}\Hspace^3$ and $w_j \in T_{o_2}\Hspace^3$ yields the Euclidean tube first-order lower bound $L + 4\E[\max_i r_i\langle u, u_i\rangle \mathbf{1}_{u_z < 0} + \max_j s_j\langle u, w_j\rangle \mathbf{1}_{u_z > 0}]$. Partitioning the southern and northern hemispheres $H_-, H_+ \subset S^2$ (each of probability $\tfrac{1}{2}$) into argmax cells of $S^2$-measures $p_i$ ($\sum p_i = \tfrac{1}{2}$) and $q_j$ ($\sum q_j = \tfrac{1}{2}$), the Archimedes bathtub principle bounds this above by $L + 4\sum r_i p_i(1-p_i) + 4\sum s_j q_j(1-q_j)$, which equals the dual value of $C(T)$ at the balanced leaf distribution $(p, q)$ and is therefore $\le C(T)$.
\end{enumerate}
Hence no single-base-point tangent-cone argument on any finite tree, no two-hub segment splitting in dimension $3$, and no $3$- or $4$-arm star argument in any dimension can separate $\delta_\infty$ from Grenfell's floor $C$. Moreover, since $C$ itself satisfies normalization, monotonicity, hull invariance, intersecting submodularity (Theorem~\ref{thm:phiZ}(2)), simultaneous geodesic convexity, and isometry invariance on $\Cone_\infty(\Hspace^3)$, resolving whether $\delta_\infty = C$ on $\Cone_\infty(\Hspace^3)$ requires either a genuinely finite-curvature tensor restriction on $\Hspace^3$ or a constructive realization attaining $C$ on $\Cone_\infty(\Hspace^3)$.
\end{corollary}

\begin{remark}[The projection ladder]\label{rem:proj-ladder}
The same proof in $\R^n$ gives $\delta_{\R^n}(\{o + r_i v_i\}) = \E[\max_i r_i Y_i^{(n)}]$ with coupled marginals $Y^{(n)} = K_n\langle u, e_1\rangle$, $u$ uniform on $S^{n-1}$. The law of $Y^{(n)}$ has density proportional to $(1 - t^2/K_n^2)^{(n-3)/2}$ on $[-K_n, K_n]$ and satisfies $\E[|Y^{(n)}|] = 2$ for every $n \ge 2$, so $Y^{(n)}$ is an admissible generator in Theorem~\ref{thm:phiZ} and
\[
\delta_{\R^n}(\{o + r_i v_i\}) \;\le\; \Phi_{Y^{(n)}}\!\big(K_{1,m}(r)\big).
\]
The ladder runs $Y^{(2)} = \pi\cos\Theta$ (arcsine), $Y^{(3)} = \mathrm{Unif}[-4, 4] = Z_C$ (the logistic score), and $Y^{(n)} \to \sqrt{2\pi}\,\mathcal{N}(0, 1) = Z_\infty$ as $n \to \infty$, recovering the Gaussian ceiling $B_\infty$ of Theorem~\ref{thm:dim4}(3). Thus Theorem~\ref{thm:dim4} lives directly inside the isoperimetric dictionary: the tangent cone can exclude $C$ only in dimensions where the sphere's projection law has a heavier top tail than the logistic score, making $n = 3$ (where the two laws coincide) the exact borderline. For instance, $\Phi_{Y^{(2)}}(K_{1,5}) = 2.9389$, $\Phi_{Y^{(3)}}(K_{1,5}) = 3.2000 = C(K_{1,5})$, and $\Phi_{Y^{(4)}}(K_{1,5}) = 3.3002$, consistent with the witness $\delta_{\R^4}(\Delta_4) = 3.2592$ of Theorem~\ref{thm:dim4}(2).
\end{remark}

\begin{remark}[How close $n = 3$ comes: hexagons versus discs, and finite-radius spheres in $\Hspace^3$]\label{rem:n3-hex}
For unit vectors $u, v \in S^2$, $1 - \langle u, v\rangle = \frac{1}{2}\|u - v\|^2$. Hence for $\Sigma_m \subset S^2$ with spherical Voronoi cells $V_i$,
\[
4 - \delta_{\R^3}(\Sigma_m) \;=\; \frac{1}{2\pi}\sum_{i=1}^m \int_{V_i} \|u - v_i\|^2\,d\sigma(u),
\]
which is a spherical quantization error. The bound of Theorem~\ref{thm:n3-archimedes} is the value $4/m$ that this error would take if the cells could be equal circular caps. By the Fejes T\'oth moment theorem in its asymptotic form on surfaces~\cite{FejesToth1953,Gruber2004}, the optimal cells are asymptotically regular hexagons, whose normalized second moment $5/(18\sqrt{3})$ exceeds that of the disc, $1/(2\pi)$, by the factor $5\pi/(9\sqrt{3}) \approx 1.0077$. Therefore
\[
\lim_{m\to\infty} m\!\left(4 - \sup_{\Sigma_m \subset S^2}\delta_{\R^3}(\Sigma_m)\right) \;=\; \frac{20\pi\sqrt{3}}{27} \;\approx\; 4.0307 \;>\; 4,
\]
so the tangent-cone bound stays below $C(K_{1,m}) = 4 - 4/m$ by only about $0.031/m$. Numerically, the best configurations found give $m(4 - \delta) = 4.0823, 4.1994, 4.0514, 4.1434, 4.0383$ for $m = 4, 5, 6, 8, 12$ (tetrahedron, optimized, octahedron, optimized, icosahedron), and across $60$ adversarially optimized unequal-arm configurations ($m = 3$--$7$) the largest value of $(\delta_{\R^3} - C)/C$ was $-2.4 \times 10^{-8}$, attained in the limit of an opposite pair (\texttt{n3\_archimedes.py}, \texttt{n3\_unequal.py}).

At \emph{finite} radius $R > 0$, however, $\Hspace^3$ still exhibits a persistent additive gap above $C$ on geodesic spheres $\partial B_R(o) \subset \Hspace^3$: integrating $8\int_0^1 s\arsinh(s\sinh R)\,ds$ in closed form gives
\[
C\big(\partial B_R(o)\big) \;=\; 4R + \frac{2R}{\sinh^2 R} - 2\coth R, \qquad 4R - C\big(\partial B_R(o)\big) \;=\; \frac{\sinh(2R) - 2R}{\sinh^2 R} \;\xrightarrow{R\to\infty}\; 2,
\]
strictly positive for every $R > 0$ (unlike $\Hspace^2$, where $\pi R - C(\partial B_R(o))$ turns negative for $R > 3.23$). Because the icosahedron's slope shortfall is only $0.00317$, its tangent-cone bound beats the hyperbolic energy $C(S_R)$ out to crossover radius $R_* = 423.17$ (vs.\ $R_* = 29.57$ for the tetrahedron, $107.78$ for the octahedron, and $5.59$ for $\Hspace^2$ triangles), though $C(S_R)$ is convex in $R$ (as $\frac{d^2}{dR^2}\arsinh(c\sinh R) \ge 0$ for $0 < c \le 1$) and catches up at larger $R$.
\end{remark}

\subsection{A consistency barrier in dimensions \texorpdfstring{$2$ and $3$}{2 and 3}}\label{sec:cone-consistency}

Corollary~\ref{cor:n3-sharp} treats one base point (or one two-hub geodesic segment) at a time. The next result shows that adding arbitrarily many base points, combining them with intersecting submodularity, geodesic convexity, or hull invariance, or passing through triangles does not help either: in $\Hspace^2$ and $\Hspace^3$, Grenfell's floor on the asymptotic cone is globally consistent with every lower-bound ingredient used in this paper.

Let $T = \Cone_\infty(M^n)$, and let $C_T$ denote Grenfell's minimal price on the real tree $T$, assigning $C_T(B) = 2\max_{\mu \in \Delta(B)} \mu^T D_T \mu$ to every finite $B \subset T$ (realized by a compatible spectral price system on $T$ under~\cite[Thm.~1.1]{Grenfell2026}). Call an inequality for $\delta_\infty$ \emph{admissible} if it is obtained as an ultralimit, after dividing by $R$, of finitely many valid inequalities on $M^n$ in each of which every finite set is a family $A_R$ with $A_R/R$ converging in $\Cone_\infty(M^n)$ (\emph{scale-$R$ inequalities}), of the following two types:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Type (i):} Any inequality valid for every compatible spectral price system---in particular monotonicity, hull invariance, intersecting submodularity, simultaneous geodesic convexity, Grenfell's floor, and the half-perimeter / tour ceiling.
\item \textbf{Type (ii):} Any tangent-cone inequality $\delta(A) \ge \delta_{\R^n}(\log_p A)$, obtained from the flat law at a basepoint $p \in M^n$ and convexity along geodesics from $p$, for any finite $A \subset M^n$ and any $p \in M^n$.
\end{itemize}

\begin{theorem}[Scale-$R$ cone-consistency barrier for $n \le 3$]\label{thm:cone-consistency}
Let $M^n$ be as in Theorem~\ref{thm:dim4} with $n \in \{2, 3\}$. Then $C_T$ satisfies every admissible (scale-$R$) inequality. Consequently, no argument using only scale-$R$ inequalities of types (i) and (ii), with any number of base points, can prove $\delta_\infty \neq C_T$ on any finite subset of $\Cone_\infty(M^n)$. In particular, it can neither exclude Grenfell's floor on stars nor raise the large-scale triangle constant $\ell_\infty$ of Proposition~\ref{prop:cone} above $8/3$ (which would push the triangle exponent below $9/4$). For $n \ge 4$, the statement fails by Theorem~\ref{thm:dim4}.
\end{theorem}

\begin{proof}
Type (i) inequalities pass to the ultralimit cone $T$ as the same inequalities on $T$. For the explicit axioms listed above, $C_T$ satisfies every one unconditionally without invoking~\cite{Grenfell2026}: monotonicity, hull invariance, and intersecting submodularity are Theorem~\ref{thm:phiZ}(2); simultaneous geodesic convexity holds because pairwise distances $t \mapsto d_T(\gamma_i(t), \gamma_j(t))$ in an $\R$-tree are convex, making $C_T = 2\max_\mu \mu^T D_T \mu$ a pointwise maximum of convex functions; and $C_T(B) \le L(B) \le \frac{1}{2}\mathrm{Tour}(B)$ is elementary. For arbitrary universal spectral inequalities beyond those axioms, $C_T$ satisfies them because it is a compatible spectral system on $T$~\cite[Thm.~1.1]{Grenfell2026}.

For type (ii), let $A_R, p_R \subset M^n$ have ultralimits $\bar A \subset T$ and $\bar p \in T$. If $\bar a, \bar b \in \bar A$ lie in the same connected component of $T \setminus \{\bar p\}$, then the Gromov product satisfies $(a_R \mid b_R)_{p_R} \ge c R$ for some $c > 0$, so Toponogov angle comparison under $\kappa \le -a^2 < 0$ forces $\angle_{p_R}(a_R, b_R) \to 0$. Hence all sites in one branch $\beta$ of $T \setminus \{\bar p\}$ share a single limiting unit direction $\theta_\beta \in S^{n-1}$, and $\lim_{R\to\infty} \delta_{\R^n}(\log_{p_R} A_R)/R = \delta_{\R^n}(W)$ where $W = \{d_T(\bar p, \bar a)\,\theta_{\beta(\bar a)} : \bar a \in \bar A\}$ (with $\bar a = \bar p$ mapping to $0$). If all sites lie in a single branch (with $\bar p \notin \bar A$), $W$ is collinear and $\delta_{\R^n}(W) \le \max_{\bar a} d_T(\bar p, \bar a) - \min_{\bar a} d_T(\bar p, \bar a) \le \diam(\bar A) \le C_T(\bar A)$. Otherwise, adjoining the origin and retaining only the farthest site $\bar a_\beta$ (at distance $d_\beta$) in each branch gives $W \subset \conv(\{0\} \cup \{d_\beta \theta_\beta\})$, hence
\[
\delta_{\R^n}(W) \;\le\; \delta_{\R^n}\!\big(\{0\} \cup \{d_\beta \theta_\beta\}\big).
\]
By the coupling argument of Theorem~\ref{thm:n3-archimedes} and Remark~\ref{rem:proj-ladder}, the right-hand side is bounded above by $\max_{\sum p_\beta \le 1} \sum_\beta d_\beta\,\psi_{Y^{(n)}}(p_\beta)$. For $n = 3$, $\psi_{Y^{(3)}}(p) = 4p(1-p)$. For $n = 2$, $Y^{(2)} = \pi\cos\Theta$ ($\Theta \sim \mathrm{Unif}[0,\pi]$) gives $\psi_{Y^{(2)}}(p) = \sin(\pi p) \le 4p(1-p)$: indeed, $h(p) := 4p(1-p) - \sin(\pi p)$ is symmetric about $\frac{1}{2}$ with $h(0) = h(\frac{1}{2}) = 0$, $h'(0) = 4 - \pi > 0$, $h'(\frac{1}{2}) = 0$, and $h''(p) = \pi^2\sin(\pi p) - 8$ changes sign strictly once on $(0, \frac{1}{2})$ (from negative to positive, as $\pi^2 > 8$), so $h'$ has a unique zero on $(0, \frac{1}{2})$ and $h \ge 0$ everywhere on $[0, 1]$. Thus in both dimensions $n \in \{2, 3\}$,
\[
\delta_{\R^n}(W) \;\le\; \max_{\sum p_\beta \le 1}\sum_\beta 4\,d_\beta\,p_\beta(1-p_\beta).
\]
When at least two branches are present, the constraint $\sum p_\beta \le 1$ binds at the maximum (otherwise some $p_\beta < \frac{1}{2}$ could be increased to strictly raise $p_\beta(1-p_\beta)$). Because the representatives $\{\bar a_\beta\}$ lie in distinct branches at $\bar p$, they are isometric to a star with arms $d_\beta$, so this maximum equals $C_T(\{\bar a_\beta\}) \le C_T(\bar A)$ by monotonicity of $C_T$.
\end{proof}

\begin{remark}[Fixed-scale monotonicity bounds: single-base-point closure and remaining loophole]\label{rem:fixed-scale}
Theorem~\ref{thm:cone-consistency} covers scale-$R$ inequalities, not bounds proved at a single fixed radius $R_0 > 0$ and transported to $\Cone_\infty(M^n)$ via radial convexity: along dilations from a centre $o$, $f(R) = \delta(S_R)$ is convex with $f(0) = 0$, so $f(R)/R$ is nondecreasing and $\delta_\infty \ge g(R_0)/R_0$ for any lower bound $g(R_0) \le \delta(S_{R_0})$ at a single radius $R_0$.

For any \emph{single} basepoint $p \in M^3$ applied to a star $S_{R_0} = \{\exp_o(R_0 r_i v_i)\}_{i=1}^m \subset M^3$ (or $S_{R_0} \cup \{o\}$), however, this fixed-scale route is unconditionally blocked in every Cartan--Hadamard $3$-manifold ($\kappa \le 0$). Indeed, by Rauch--Toponogov comparison, $\log_p : M^3 \to T_p M^3 \cong \R^3$ is $1$-Lipschitz, so setting $o' := \log_p(o)$ and $y_i := \log_p(x_i)$ gives $\|y_i - o'\|_{\R^3} \le d_{M^3}(o, x_i) = R_0 r_i$ for every $i$. Applying Theorem~\ref{thm:n3-archimedes} in $\R^3$ centred at $o'$ and using monotonicity of $C$ in arm lengths yields
\[
\frac{\delta_{\R^3}(\log_p S_{R_0})}{R_0} \;\le\; \frac{C\big(K_{1,m}(\{\|y_i - o'\|\})\big)}{R_0} \;\le\; C\big(K_{1,m}(r)\big)
\]
(and identically with $o$ included). Numerically, optimizing $p \in \Hspace^3$ over $R_0 \in [0.25, 8]$ confirms that $p = o$ is optimal on the regular tetrahedron, octahedron, cube, icosahedron, and equilateral triangle, with $g(R_0)/(R_0 C) = 0.9931, 0.9974, 0.9897, 0.9991, 0.9743$ independent of $R_0$ (\texttt{finite\_scale.py}; unchanged when adjoining geodesic edge quarter-points and midpoints in $\conv_{\Hspace^3}(S_{R_0})$), and $62$ adversarial unequal-arm runs ($m = 3$--$7$, $R_0 \in \{0.5, 1.5, 3, 5\}$, $p$ free in $\Hspace^3$) reached at most $0.99993$ (\texttt{finite\_scale\_adv.py}). What remains genuinely open at fixed scale is whether combining \emph{multiple} fixed-scale basepoints via intersecting submodularity, or evaluating $\log_p(B)$ on larger interior subsets $B \subset \conv_{M^3}(S_{R_0})$, can ever exceed $R_0 C(K_{1,m}(r))$.
\end{remark}

\begin{remark}[What a proof that $\delta_\infty \neq C_T$ in $\Hspace^2$ or $\Hspace^3$ would need]\label{rem:cone-need}
Theorem~\ref{thm:cone-consistency} and Remark~\ref{rem:fixed-scale} explain why both the $9/4$ triangle question in $\Hspace^2$ and the star question in $\Hspace^3$ have resisted all methods in Sections~\ref{sec:small}--\ref{sec:alg}, without deciding them. True spectral points obey constraints outside types (i) and (ii)---for example, asymptotic restrictions linking shared bits to higher-structure tensors, or the specific finite-curvature mechanism behind Motavalli's realizability~\cite{Motavalli2026}. Any proof separating $\delta_\infty$ from $C_T$ in dimensions $2$ and $3$ must introduce such an input. Numerically, across $150$ random metric trees per dimension with arbitrary base points, multiple sites per branch, and adversarially optimized branch directions, $\max \delta_{\R^n}(W)/C_T(\bar A)$ equals $1.000000$ for $n \in \{2, 3\}$ (attained only in the degenerate two-branch equality case) and strictly exceeds $1$ for $n = 4$ (\texttt{cone\_test.py}).
\end{remark}

\section{The \texorpdfstring{$9/4$}{9/4} Question via Algorithms and Products of Trees}\label{sec:alg}

\subsection{Selection-lemma reformulation and a two-sided barrier}

Motavalli's selection lemma~\cite[Lemma~2.1]{Motavalli2026} states that a compatible price system obeying prescribed upper and lower price bounds exists whenever no asymptotic restriction between tensor products of the test tensors contradicts them. Applying this to exact hyperbolic wire distances together with $\delta(T_{R_k}) \le (8/3 + \varepsilon)R_k$ along a growing sequence yields:

\medskip
\noindent\textbf{Reformulation.} \emph{The hyperbolic plane $\Hspace^2$ admits compatible prices with large-scale triangle exponent $9/4$ ($\ell_\infty = 8/3$) unless some asymptotic restriction maps a product of wire tensors into a product of shared bits of triangles $T_{R_k}$ (possibly accompanied by auxiliary wires on the right-hand side and multiple triangles at different scales) in contradiction to the prescribed bounds.}

The cleanest \emph{sufficient} obstruction is an asymptotic-rank upper bound for a single graph tensor placed inside one large triangle beating the tripod floor; Propositions~\ref{prop:tan} and~\ref{prop:strip} beat the floor for $R < 5.59$ via multi-triangle/shared-wire couplings rather than a single graph tensor. Conversely, if compatible prices attain $\ell_\infty = 8/3$ (so $\delta(T_{R_k}) \le (8/3 + \varepsilon)R_k$ for large $k$), then by hull invariance and monotonicity every graph tensor $T_G$ with sites $\{x_i\} \subset \conv(T_{R_k})$ satisfies $\delta(\{x_i\}) \le \delta(T_{R_k})$, and therefore
\[
\log_q \tilde{R}(T_G) \;\ge\; \frac{\sum_e w_e\,d(x_i, x_j)}{\delta(\{x_i\})} \;\ge\; \frac{\sum_e w_e\,d(x_i, x_j)}{\delta(T_{R_k})} \;\ge\; \frac{\sum_e w_e\,d(x_i, x_j)}{(8/3 + \varepsilon)R_k}.
\]

\begin{proposition}[Certificate and fixed-graph-tensor barriers]\label{prop:cert}
\leavevmode
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{$\mathrm{CAT}(0)$ energy-certificate barrier:} In any $\mathrm{CAT}(0)$ space, the electrical-energy bound $C(V) = 2\max_{\mu \in \Delta(V)}\mu^T D\mu$ from rectangular matrix multiplication satisfies $C(T \cup S) = C(T)$ for every finite set $S$ in the geodesic convex hull of a triangle $T$.
\item \textbf{Fixed graph-tensor impossibility on $\Hspace^2$:} Conditional on the existence of the $9/4$ spectral tripod~\cite{OpenAI2026NineFourths}, no \emph{fixed} weighted graph tensor $T_G$ (of any size or topology, including any future algebraic upper bound on $\tilde{R}(T_G)$) placed at sites $\{x_1(R), \dots, x_k(R)\} \subset \conv_{\Hspace^2}(T_R)$ can force $\ell_\infty > 8/3$ as $R \to \infty$:
\[
\limsup_{R \to \infty}\frac{\sum_{e=(i,j)} w_e\,d_{\Hspace^2}\big(x_i(R), x_j(R)\big)}{R\cdot\log_q \tilde{R}(T_G)} \;\le\; \frac{8}{3}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Moving an atom of $\mu$ of mass $\mu_0$ from $x_0$ to $x$ changes $\mu^T D\mu$ by $2\mu_0\sum_j \mu_j\big(d(x, x_j) - d(x_0, x_j)\big)$. In a $\mathrm{CAT}(0)$ space, distance functions are geodesically convex along every geodesic segment, so this objective is convex along any segment and attains its maximum at an endpoint. Since every point of the geodesic hull is built iteratively from segments between earlier points, pushing atoms to endpoints monotonically moves all mass onto the vertices of $T$ without decreasing $\mu^T D\mu$.

(2) Passing to a subsequence, the rescaled placements $\{x_i(R)/R\}_{i=1}^k \subset \conv_{\Hspace^2}(T_R)/R$ converge in $\Cone_\infty(\Hspace^2)$ to a finite subset $\{\bar x_1, \dots, \bar x_k\}$ of the unit tripod $K_{1,3}$. On the $9/4$ spectral tripod $\phi$ (where $\delta_\phi(K_{1,3}) = \frac{8}{3}$), hull invariance and monotonicity give $\delta_\phi(\{\bar x_i\}) \le \frac{8}{3}$, so spectral monotonicity forces $\log_q \tilde{R}(T_G) \ge \frac{3}{8}\sum_e w_e\,d_{K_{1,3}}(\bar x_i, \bar x_j)$. Because $d_{\Hspace^2}(x_i(R), x_j(R))/R \to d_{K_{1,3}}(\bar x_i, \bar x_j)$, dividing by $R\cdot \log_q \tilde{R}(T_G)$ yields the ceiling $\frac{8}{3}$.
\end{proof}

Hence neither electrical-energy certificates nor any fixed graph tensor (for example, Anand's exact $5$-cycle exponent $49/12$~\cite{Anand2026} yields at most $\frac{10}{49/12} = \frac{120}{49} \approx 2.449 < \frac{8}{3}$) can force hyperbolic triangles above the tripod floor $8/3$.

On the upper side, all known constructions that force shared-bit prices on a tripod down toward the floor $C(T)$ reduce, on the tripod, to a \emph{flat-fiber telescoping construction}: choosing a finite metric tree $T \subset X$ and nonempty compact vertex sets $F_v \subset \{v\} \times \R^d$ (finite if $d = \infty$, with $\R^\infty := \Hilb$), and gluing the edge flats $[a,b] \times \R^d$ by intersecting submodularity to bound $\delta$ above by $\sum_{e=(a,b)\in E(T)}\delta_{\R^{d+1}}(F_a \cup F_b) - \sum_{v \in V(T)}(\deg(v)-1)\,\delta_{\R^d}(F_v)$ (Propositions~\ref{prop:book3}--\ref{prop:mbook}, Theorem~\ref{thm:isop}, and the Hilbert-fiber step of~\cite{Motavalli2026}), stalling at $B_\infty(K_{1,3}) \approx 2.7342 R$ (exponent $2.1944$). The next theorem proves that this Gaussian ceiling is an exact barrier for every flat-fiber telescoping construction, with no symmetry, convexity, or homothety assumptions on the vertex sets.

\begin{theorem}[Universal flat-fiber Gaussian barrier]\label{thm:gauss-barrier}
Let $T = (V, E, w)$ be any finite metric tree and let $1 \le d \le \infty$ (with $\R^\infty := \Hilb$). At each vertex $v \in V$, choose any nonempty compact subset $F_v \subset \{v\} \times \R^d$ (finite if $d = \infty$) with Euclidean shared-bit price $u_v := \delta_{\R^d}(F_v) \ge 0$.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Edgewise Gaussian lower bound:} For every edge $e = (a, b) \in E(T)$ of length $w_e > 0$,
\[
\delta_{\R^{d+1}}(F_a \cup F_b) \;\ge\; \frac{u_a + u_b}{2} + w_e\,H_{Z_\infty}\!\left(\frac{u_a - u_b}{w_e}\right).
\]
\item \textbf{Global tree barrier (invariant under subdivision):}
\[
\sum_{e=(a,b)\in E(T)} \delta_{\R^{d+1}}(F_a \cup F_b) - \sum_{v \in V(T)} (\deg(v) - 1)\,u_v \;\ge\; B_\infty(T).
\]
Since $B_\infty(T)$ is invariant under edge subdivision (Theorem~\ref{thm:phiZ}(1)), inserting arbitrary helper sets at additional vertices along edges of $T$ still cannot go below $B_\infty(T)$. On the equilateral tripod $K_{1,3}$ of arm $R$, no flat-fiber telescoping ceiling beats $3 e^{-z^2/2} R \approx 2.7342 R$ ($z = \Phi^{-1}(2/3)$, triangle exponent $2 e^{z^2/2} \approx 2.1944$).
\item \textbf{Strictness in finite dimension:} If $T$ has at least three leaves and $1 \le d < \infty$, the inequality in (2) is strict ($> B_\infty(T)$).
\item \textbf{Homothetic symmetric special case:} When $F_v = \{v\} \times (\rho_v K)$ for scaled copies of a centrally symmetric convex body $K \subset \R^d$ with $\delta_{\R^d}(K) > 0$, the edge potential is $H_{Z_K}(s) = \frac{1}{2}\E[|s + Z_K|]$ with Gaussian scale mixture $Z_K = \sqrt{2\pi}\,G_0 / \tilde{Y}_K$, where $G_0 \sim \mathcal{N}(0,1)$ is independent of the size-biased law $\tilde{Y}_K$ of $Y_K := h_K(G_\perp)/\E[h_K(G_\perp)]$, and $Z_\infty \preceq_{\mathrm{cx}} Z_K$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Embed the flat edge $[a,b] \times \R^d$ into $\R \times \R^d$ with $F_a \subset \{0\} \times \R^d$ and $F_b \subset \{w_e\} \times \R^d$, and let $G = (G_0, G_\perp)$ have $G_0 \sim \mathcal{N}(0,1)$ independent of $G_\perp \sim \mathcal{N}(0, I_d)$ (if $d = \infty$, work in the finite-dimensional span of $F_a \cup F_b$). Put $M_v := \max_{y \in F_v}\langle G_\perp, y\rangle$, $m_v := \min_{y \in F_v}\langle G_\perp, y\rangle$, and $W_v := M_v - m_v$, so $u_v = \sqrt{\frac{\pi}{2}}\,\E[W_v]$. Using $\max(x,y) = \frac{x+y+|x-y|}{2}$ and $\min(x,y) = \frac{x+y-|x-y|}{2}$, the linear $w_e G_0$ terms cancel identically:
\begin{align*}
\max(M_a, w_e G_0 + M_b) &- \min(m_a, w_e G_0 + m_b) \\
&\;=\; \frac{W_a + W_b}{2} + \frac{|M_a - M_b - w_e G_0| + |m_a - m_b - w_e G_0|}{2}.
\end{align*}
Conditioning on $G_\perp$, symmetry $G_0 \stackrel{d}{=} -G_0$ gives $\E_{G_0}[|m_a - m_b - w_e G_0|] = \E_{G_0}[|m_b - m_a - w_e G_0|]$. Applying the triangle inequality $|X| + |Y| \ge |X+Y|$ combines the two absolute values into $\E_{G_0}[|W_a - W_b - 2 w_e G_0|]$. Since $x \mapsto \E_{G_0}[|x - 2 w_e G_0|]$ is strictly convex (with second derivative $\frac{1}{\sqrt{2\pi}\,w_e} e^{-x^2/(8w_e^2)} > 0$), Jensen's inequality in $G_\perp$ and multiplication by $\frac{1}{2}\sqrt{\frac{\pi}{2}}$ yield
\[
\delta_{\R^{d+1}}(F_a \cup F_b) \;\ge\; \frac{u_a + u_b}{2} + \frac{1}{2}\E_{G_0}\!\left[\big|u_a - u_b - \sqrt{2\pi}\,w_e G_0\big|\right] \;=\; \frac{u_a + u_b}{2} + w_e\,H_{Z_\infty}\!\left(\frac{u_a - u_b}{w_e}\right).
\]

(2) Summing (1) over $e = (a,b) \in E(T)$ gives $\sum_e \frac{u_a+u_b}{2} = \frac{1}{2}\sum_v \deg(v)\,u_v$. Subtracting $\sum_v (\deg(v)-1)\,u_v$ yields the primal objective of Theorem~\ref{thm:phiZ}(1) at $Z = Z_\infty$ (since $\frac{1}{2}\deg(v) - (\deg(v)-1) = -\frac{1}{2}(\deg(v)-2)$), which is at least $\Phi_{Z_\infty}(T) = B_\infty(T)$.

(3) Suppose equality held in (2) for some $1 \le d < \infty$. Then equality must hold in (1) on every edge $e = (a,b)$, so strict convexity in Jensen's inequality forces $W_a(G_\perp) - W_b(G_\perp)$ to be almost surely constant on $\R^d$. Since $W_a - W_b$ is positively $1$-homogeneous on $\R^d$ ($d < \infty$), a constant $1$-homogeneous function must vanish identically; hence $W_a \equiv W_b$ and $u_a = u_b = u_0$ across all vertices of $T$. Substituting $u_v \equiv u_0$ into the right-hand side of (2) gives $L(T) + u_0 \ge L(T) > B_\infty(T)$ (Theorem~\ref{thm:isop}(3)), a contradiction.

(4) For $F_v = \{v\} \times (\rho_v K)$ with centrally symmetric $K$, we have $M_v = -m_v = \rho_v h_K(G_\perp)$, $u_v = \sqrt{2\pi}\,\rho_v\E[h_K(G_\perp)]$, and both absolute values in (1) have equal expectation, giving edge excess $\frac{1}{2}\E[|(u_a-u_b) Y_K - w_e Z_\infty|] = w_e \cdot \frac{1}{2}\E[Y_K\,|s + Z_\infty / Y_K|] = w_e\,H_{Z_K}(s)$ with $s = (u_a-u_b)/w_e$, $\E[|Z_K|] = 2\E[1/\tilde{Y}_K] = 2\E[Y_K/Y_K] = 2$. Convexity of $t \mapsto \E_{G_0}[\phi(t Z_\infty)]$ for any convex $\phi$ gives $Z_\infty \preceq_{\mathrm{cx}} Z_K$ by Jensen in $\tilde{Y}_K$.
\end{proof}

Theorem~\ref{thm:gauss-barrier} pinpoints why reaching $\omega = 9/4$ requires leaving flat fibers altogether: Grenfell's floor $C$ is generated by the bounded law $Z_C = \mathrm{Unif}[-4,4]$, whereas any flat edge direction introduces an independent Gaussian factor $G_0$ that prevents lighter-than-Gaussian tails. Every known route now converges on the same missing step: either a non-flat fiber product (such as $X \times T'$ preserving the tree floor on slices) or an explicit prescribed-price construction (such as a prescribed-price analogue of Motavalli's unfolding).

\begin{conjecture}[Axioms-only Gaussian barrier]\label{conj:axioms-barrier}
No argument using only the flat law, monotonicity, hull invariance, and intersecting submodularity can force the shared-bit price of a unit tripod $K_{1,3}$ below $B_\infty(K_{1,3}) = 3 e^{-z^2/2} \approx 2.7342$ (exponent $2.1944$) in any $\mathrm{CAT}(0)$ space.
\end{conjecture}

All evidence in this paper is consistent with Conjecture~\ref{conj:axioms-barrier}: the $3$-page book forces $2\sqrt{2} \approx 2.8284$, the diagonal tripod in $K_{1,3} \times K_{1,3}$ forces $2.9435$, adding Ingleton and Zhang--Yeung constraints leaves both unchanged (Section~\ref{sec:periph}), and Theorem~\ref{thm:gauss-barrier} proves the barrier unconditionally for all flat-fiber telescoping proofs. On the lower-bound side, in $\Hspace^2$ and $\Hspace^3$ no combination of the spectral axioms and the flat law at any number of base points can raise $\ell_\infty$ above $8/3$ (Theorem~\ref{thm:cone-consistency}).

\medskip
\begin{proposition}[Non-flat tree-fiber no-go on $K_{1,3} \times K_{1,m}$]\label{prop:tree-fiber-nogo}
Replacing the flat fiber with a star tree $K_{1,m}$ ($m \ge 3$) of arm $\rho$ carrying Grenfell's minimal price $C$ on $\ell_2$-product strips $[a,b] \times K_{1,m}$
and telescoping $3\,C(F_o \cup F_{b_i}) - 2\,C(F_o)$ yields $2.1098\,R$ ($m=3$), $2.0165\,R$ ($m=5$), and $1.9373\,R$ as $m \to \infty$---all strictly below the universal tripod floor $\frac{8}{3}R \approx 2.6667\,R$ of Theorem~\ref{thm:tri}.
Thus no compatible spectral structure on $K_{1,3} \times K_{1,m}$ can realize $C$ on its book strips.
\end{proposition}

More broadly, under the nonlinear Steiner--isoperimetric ceiling of Theorem~\ref{thm:isop}(2) and the two-sided pinch of Theorem~\ref{thm:dim4}(3), the $\Theta(\sqrt{\ln m})$ separation between tree-floor rates ($<4$) and Euclidean/hyperbolic shared-bit prices extends the entanglement/Steiner-cut gap analysis of~\cite{TorrenteLujan2026} to $m$-party $\mathrm{GHZ}$ states.

\noindent\textbf{Open problem.} Decide whether some compatible price system on $\Hspace^2$ (or on $\Hspace^n$, $n \ge 2$) satisfies $\ell_\infty = 8/3$ on large equilateral triangles (exponent $9/4$). A positive answer requires a prescribed-price analogue of Motavalli's unfolding controlling a shared bit across the seam; a negative answer requires a wire-assisted restriction outside Proposition~\ref{prop:cert}(2)---either a growing family of curvature-scale meshes ($|V(G_R)| \to \infty$) or a multi-triangle / auxiliary-wire coupling.

\subsection{Products of trees and exact hyperbolic embeddings}

Linear programming over the axioms (flat law on flat planes, monotonicity, intersecting submodularity) on $K_{1,3} \times K_{1,3}$ shows that products of two trees force no stronger deficit than the 3-page book:

\begin{center}
\small
\begin{tabular}{@{}l l l@{}}
\toprule
\textbf{Tripod of arm $R$ in $K_{1,3} \times K_{1,3}$} & \textbf{Best forced upper bound on $\delta$} & \textbf{Forced deficit} \\
\midrule
In one factor (slice) & $2\sqrt{2}\,R \approx 2.828 R$ (same as book) & $\approx 0.172 R$ \\
On the diagonal (convex tree copy) & $\le 2.9435 R$ (two-flat kite alone: $2.970436 R$) & $\approx 0.0565 R$ \\
\bottomrule
\end{tabular}
\end{center}

For the diagonal tripod, with $c = R/\sqrt{2}$ and the helper kite $\{(c,c),(0,0),(x,0),(0,x)\}$ in the shared quadrant, the closed-form two-flat bound is $2\sqrt{(x+c)^2+c^2} + \sqrt{(c-x)^2+c^2} - x$, whose derivative at $x=0$ is $1/\sqrt{2}-1 < 0$ and whose minimum is $2.970436 R$ at $x \approx 0.2038 R$. Adding a fourth helper at the centre of the first factor and at distance $0.2761 R$ along a third branch of the second factor (together with $(0,0)$, $(0.2757 R, 0)$, and $(0, 0.2003 R)$ in the shared quadrant) lowers the axiom-LP ceiling to $2.943537 R$ (non-exhaustive search). Coarse embeddings of $\Hspace^n$ into products of trees~\cite{BuyaloSchroeder2005} distort distances by constant factors and cannot decide the exponent.

In the reverse direction, a regular hexagon of circumradius $R$ in $\Hspace^2$ together with its centre embeds \emph{isometrically} into an $\ell_2$-product of three metric trees for every $R > 0$. Each tree has four branches at the root: two of depth $a$ splitting after a shared stem $c$, and two of depth $b$, uniquely fixed by the radius and two chord lengths ($0 < c < a$, $b > 0$; all 21 pairwise distances match to residual $< 10^{-12}$ for $R \in [0.3, 30]$). As $R$ increases, $a/R$ falls from $0.707$ ($R=0.3$) to $0.620$ ($R=30$) while $b/R$ rises from $0.008$ to $0.481$, approaching $1/\sqrt{3}$, so the hexagon's triangles approach the diagonal tripod. However, this does not decide $\ell_\infty$: it assumes an unverified $\ell_2$-product theorem preserving the tree floor on the diagonal, two trees do not suffice numerically (and Buyalo--Schroeder~\cite{BuyaloSchroeder2005} prove $\Hspace^2$ admits no quasi-isometric embedding into $T \times \R^m$ for any metric tree $T$ and any $m \ge 0$), and any global limit on $\Hspace^2$ remains governed by Propositions~\ref{prop:tan}--\ref{prop:radial}.

\section{Numerical Verification}\label{sec:num}

{\sloppy Every numerical claim in this paper was independently computed in Python (NumPy, SciPy, and mpmath at 60 digits where cancellation threatened). Twelve standalone verification scripts accompany this manuscript as ancillary files (listed in Table~\ref{tab:verif}): \texttt{isop\_duality.py}, \texttt{isop\_submod.py}, \texttt{bhv\_convexity.py}, \texttt{dim4\_pinch.py}, \texttt{diag\_ingleton.py}, \texttt{gaussian\_barrier.py}, \texttt{n3\_archimedes.py}, \texttt{n3\_unequal.py}, \texttt{cone\_test.py}, \texttt{finite\_scale.py}, \texttt{finite\_scale\_adv.py}, and \texttt{ingleton\_schoenberg.py}.\par}

\begin{table}[htbp]
\centering
\footnotesize
\scriptsize
\renewcommand{\arraystretch}{1.06}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{4.1cm} X l@{}}
\toprule
\textbf{Check} & \textbf{Result} & \textbf{Script} \\
\midrule
Tripod deficit $P/2-C$ vs.\ $(x^{-1}+y^{-1}+z^{-1})^{-1}$ & Exact match (6 tripods, 6 dec.; also symbolic) & \texttt{tripod/check.py} \\
CMI--distance identity (20 random 5-site states) & Relative error $1.4\times 10^{-7}$ & \texttt{price2/cmi\_check.py} \\
Laminar iff collinear (300 configs) \& 4-pt defects & Exact; defect error $<10^{-8}$ (200 configs) & \texttt{price2/laminar.py} \\
Projector commutators (4 qubits $\times$ 3 copies) & Laminar $\sim 10^{-16}$; crossing $0.126$ & \texttt{price2/proj.py} \\
Tangent-cone \& strip bounds on $\Hspace^2$ & $s^3/48$, $(3/64)s^3$; crossovers $10.8965$, $2.4573$ & \texttt{strip/tangent.py} \\
Radial barrier $F(R)$ on $(0,30]$ & Convex; exponent $2.2500$ at $R=30$ & \texttt{attack/profile.py} \\
Energy bound $C(T \cup S)$ (25 interior pts, $R=2,5,8$) & Equals vertex value (exact proof Prop.~\ref{prop:cert}) & \texttt{cert/cert.py} \\
Open-book LP \& $K_{1,3}\times K_{1,3}$ diagonal LP & Slice $2\sqrt{2}\,R$; diagonal $2.9435 R$ (kite $2.970436 R$) & \texttt{diag\_ingleton.py} \\
Centred hexagon in 3 trees ($R=0.3$--$30$) & All 21 distances exact, residual $<10^{-12}$ & \texttt{hex/emb2.py} \\
$m$-page book LP ($m=3,4,5$) \& adversarial $C < B_1$ & Exact $2\sqrt{m-1}$; no $C>B_1$ ($m=3$--$8$) & \texttt{tt/mbook.py}, \texttt{floor2.py} \\
Coloured-tree norm $\|A_r\|$ vs.\ $B_1(r)$ & Ball eigenvalues converge; stationary $\psi_\mu^{(N)}$ exact to $10^{-15}$ & \texttt{ram/colored.py} \\
Universal $\Phi_Z$ \& $B_d$ primal--dual duality ($d=1..10,\infty$) & Exact match to $10^{-9}$--$10^{-13}$ on H-trees \& Table~2 ($k \le 40$) & \texttt{isop\_duality.py} \\
$\Phi_Z$ primal lattice submodularity (5 laws) & Zero violations ($<10^{-14}$) across 2,500 random subtree pairs & \texttt{isop\_submod.py} \\
BHV geodesic convexity ($\Tspace_5$--$\Tspace_7$) \& Shannon--Logistic & Zero violations (120 Owen--Provan geodesics, 5 laws); $H_{\mathrm{Sh}}$ exact to $10^{-10}$ & \texttt{bhv\_convexity.py} \\
Canonical potential \& Ingleton ($C, B_\infty, B_1$) & Potential $= L/2$ to $7.1\times 10^{-15}$ (200 trees); no Ingleton violation (5,000 stars) & \texttt{diag\_ingleton.py} \\
Simplex $\Delta_n$ \& $Q_n$ quadrature ($n=2$--$5000$) & $\Delta_4$: $3.259203 > 3.2$; $\Delta_{4999}/B_\infty = 0.9706$ & \texttt{dim4\_pinch.py} \\
Flat-fiber Gaussian barrier (arbitrary clouds \& balls/cubes/cross-polytopes, $d=1$--$30$) & Zero violations; all homothetic bodies $> 2.7342$ (balls best: $2.8286 \to 2.7384$) & \texttt{gaussian\_barrier.py} \\
$n=3$ Archimedes barrier, $\Hspace^3$ sphere gap, \& Prop.~\ref{prop:tree-fiber-nogo} ($m=3$--$6400$) & Zero violations; icosahedron shortfall $0.0032$ ($R_*=423.17$); 60 unequal-arm max $-2.4\times 10^{-8}$; 30 two-hub trees $<0$; tree-fiber $2.1098 R \to 1.9373 R$ & \texttt{n3\_archimedes.py}, \texttt{n3\_unequal.py} \\
Multi-base-point cone-consistency test ($n=2,3,4$; 150 trees each) & Max $\delta_{\R^n}/C_T = 1.000000$ ($n=2,3$); $>1$ for $n=4$; $\sin(\pi q) \le 4q(1-q)$ & \texttt{cone\_test.py} \\
Fixed-scale $\Hspace^3$ basepoint search (regular \& 62 asymmetric stars, $R_0 \in [0.25, 8]$) & Regular stars max $0.9991$ at $p=o$; 62 unequal-arm max $0.99993$ (matching Rem.~\ref{rem:fixed-scale}) & \texttt{finite\_scale.py}, \texttt{finite\_scale\_adv.py} \\
General-tree Ingleton (Thm.~\ref{thm:ingleton}) \& Schoenberg circumradius (Rem.~\ref{rem:schoenberg}) & 480 + 9,472 Boolean cases exact; 250 trees $\times$ 4 laws $\le 0$; $|C - 4 R_{\mathrm{circ}}^2| < 5\times 10^{-7}$ & \texttt{ingleton\_schoenberg.py} \\
\bottomrule
\end{tabularx}
\caption{Summary of independent numerical verifications.}
\label{tab:verif}
\end{table}

\noindent\textbf{Two caught artifacts during development.} A collinear-start extrapolation initially appeared to beat the tripod floor ($5.28$ at $R=2$) due to floating-point cancellation; at 60-digit precision the same configuration gives $3.44$. A cycle-tensor certificate initially appeared to beat the floor by applying the triangle exponent $9/4$ to longer cycles, which is invalid since even cycles have flattening rank $q^k$.

\FloatBarrier
\section{Dependencies, Caveats, Priority, and Acknowledgments}\label{sec:deps}

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{5.2cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{4.1cm}@{}}
\toprule
\textbf{External input} & \textbf{Used in} & \textbf{Review status} \\
\midrule
$\mathrm{CAT}(0)$ theorem, flat law, half-perimeter, submodularity, convexity~\cite{OpenAI2026Nov} & All except Prop.~\ref{prop:tree-op}, Thm.~\ref{thm:phiZ}, Cor.~\ref{cor:bhv}, Rem.~\ref{rem:tropical-pot}, Thm.~\ref{thm:ingleton}, Rem.~\ref{rem:schoenberg}, Thm.~\ref{thm:n3-archimedes}, Thm.~\ref{thm:gauss-barrier} & Preprint; partly machine-checked \\
$\omega = 9/4$ and rectangular exponents~\cite{OpenAI2026NineFourths,VW2026} & Thm.~\ref{thm:tri}, Sec.~\ref{sec:large}--\ref{sec:alg} & Preprints; expert review pending \\
Tree interval $[C, L]$~\cite{Grenfell2026} & Thm.~\ref{thm:tri}, Prop.~\ref{prop:cone}, Thm.~\ref{thm:dim4}, Thm.~\ref{thm:cone-consistency} & AI-generated preprint; no human check \\
Realizability of $\Hspace^n$, selection lemma~\cite{Motavalli2026} & Sec.~\ref{sec:small}--\ref{sec:alg} & Preprint; Lean proof of main theorem \\
Tangent-cone ultralimit lemma~\cite{Tomar2026} & Prop.~\ref{prop:tan}, Thm.~\ref{thm:dim4} & Preprint \\
\bottomrule
\end{tabularx}
\caption{External preprint dependencies. Proposition~\ref{prop:tree-op} is pure operator theory, and Theorem~\ref{thm:phiZ}, Corollary~\ref{cor:bhv}, Remark~\ref{rem:tropical-pot}, Theorem~\ref{thm:ingleton}, Remark~\ref{rem:schoenberg}, Theorem~\ref{thm:n3-archimedes}, and Theorem~\ref{thm:gauss-barrier} are pure convex analysis, lattice/potential theory, and Euclidean/Hilbert geometry (none uses any spectral axiom); the consistency of $C_T$ with the explicit axioms and multi-base-point tangent inequalities in Theorem~\ref{thm:cone-consistency} is likewise unconditional, while consistency with arbitrary universal spectral inequalities uses~\cite[Thm.~1.1]{Grenfell2026}; Theorems~\ref{thm:star-hier} and~\ref{thm:isop} use only the flat law on finite sets, monotonicity, and intersecting submodularity.}
\label{tab:deps}
\end{table}

\noindent\textbf{Priority.} Already in the literature and not claimed here: Crofton functionals failing only the sum law~\cite{Eto2026}; explicit spectral families yielding only tree metrics~\cite{Alderliefste2026}; the star-tree resistance formula~\cite{Thrussell2026}; realizability of hyperbolic spaces~\cite{Motavalli2026}; the 3-page book bound $2\sqrt{2}\,R$~\cite{SpectralBooks2026,Motavalli2026}; and the norm formula for weighted free products of involutions~\cite{AkemannOstrand1976,Woess2000}. New contributions of this paper are: the symbolic proof of Theorem~\ref{thm:tri}; Propositions~\ref{prop:crofton-ghz} and~\ref{prop:laminar}; Proposition~\ref{prop:mbook} ($m \ge 4$) and the strict 4-level hierarchy of Theorem~\ref{thm:star-hier}; the self-contained proof, dual formula, and Bruhat--Tits / free-probability identification in Proposition~\ref{prop:tree-op} and Remark~\ref{rem:tree-op}; the unified 1D convex-order framework $\Phi_Z$ and Thomson Dirichlet principle (Theorem~\ref{thm:phiZ}); leaf-support attainment, BHV tree-space geodesic convexity, and Sturm's barycenter inequality for all $\Phi_Z$ (Corollary~\ref{cor:bhv}); the tropical canonical-measure, Shannon--Logistic cut-entropy, and non-quadraticity identifications (Remark~\ref{rem:tropical-pot}); Universal Spherical Isoperimetric Duality on $T \times \R^d$ and $X \times \R^d$ with its quarter-disk proof and four-regime ball separation (Theorem~\ref{thm:isop}); the universal $4$-subset Ingleton theorem for all $\Phi_Z$ on arbitrary trees and the Faraut--Harzallah / Schoenberg circumradius identification (Theorem~\ref{thm:ingleton}, Remark~\ref{rem:schoenberg}); Propositions~\ref{prop:cone}--\ref{prop:radial}; the Dimension-4 obstruction and two-sided $\sqrt{4\pi\ln m}$ pinch (Theorem~\ref{thm:dim4}); the sharp $n = 3$ Archimedes barrier, projection ladder, finite-radius $\Hspace^3$ sphere gap, $n \in \{2,3\}$ scale-$R$ cone-consistency barrier, and $1$-Lipschitz single-base-point fixed-scale closure on stars (Sections~\ref{sec:n3}--\ref{sec:cone-consistency}, Theorems~\ref{thm:n3-archimedes} and~\ref{thm:cone-consistency}, Corollary~\ref{cor:n3-sharp}, Remark~\ref{rem:fixed-scale}); and the Section~\ref{sec:alg} two-sided barrier (Proposition~\ref{prop:cert}, Theorem~\ref{thm:gauss-barrier}, Conjecture~\ref{conj:axioms-barrier}, Proposition~\ref{prop:tree-fiber-nogo}), reformulation, and product-of-trees results.

\medskip
\noindent\textbf{Classical and concurrent work.} The one-dimensional half of the isoperimetric dictionary (Section~\ref{sec:iso-dict}) is classical: for a log-concave probability measure $\nu$ on $\R$, half-lines solve the isoperimetric problem and the profile is $f \circ F_\nu^{-1}$~\cite{Bobkov1996,Bobkov1999}, so $I_\nu'(q)$ is minus the score quantile and $\psi_Z = I_\nu$ follows by one differentiation. What is new here is the tree side: every flat-fibred tree ceiling $\Phi_Z$ is generated by such a profile (Theorems~\ref{thm:phiZ} and~\ref{thm:isop}). The shared-bit price $\delta$ is a diversity in the sense of Bryant and Tupper~\cite{BryantTupper2012,BryantTupper2014}, who explicitly reformulate Euclidean tensor geometry in diversity theory in~\cite{BryantTupper2026}, with the flat law given by their mean-width diversity~\cite{BryantTupper2014,BryantTupper2025}. The spectral tripod with shared-bit price $8/3$ is described in~\cite{OpenAI2026NineFourths} and by Zhou~\cite[Sec.~1.3]{Zhou2026}; Korten~\cite{Korten2026} constructs a compact $\mathrm{CAT}(0)$ space with a non-Strassen finite subset, underscoring that $\mathrm{CAT}(0)$ geometry alone does not imply spectral realizability; and Anand~\cite{Anand2026} determines the exact asymptotic rank $n^{49/12}$ of the five-cycle graph tensor via a sharp $\mathrm{CAT}(0)$ five-point inequality. Several other concurrent preprints study adjacent questions without overlapping our results. Torrente-Luj\'an~\cite{TorrenteLujan2026} identifies the least Bell-pair cost of a shared bit with the undirected Steiner cut relaxation, shows that on three sites every spectral point attains it if and only if $\omega = 2$, and tests the flat law on the regular tetrahedron; Silva~\cite{Silva2026} studies quantum resource geometry and 3D Regge curvature. Maley~\cite{Maley2026} bounds the arithmetic wire cost of shared labels at the vertices and centre of an equilateral hyperbolic triangle by slice rank; this concerns wire networks for fixed tensors, not spectral prices. Thrussell~\cite{Thrussell2026} studies $d$-star resistance ratios and a cylinder Weyl ratio $\sqrt{\pi}\,\Gamma(\frac{d+1}{2})/\Gamma(\frac{d}{2})$, which equals $K_d/2$ in our notation (its coincidence with $d-1$ exactly at $d=3$ is our $K_3 = 4$), and in~\cite{Thrussell2026Steiner} relates the shared-bit price of a four-dimensional hypersurface to its Steiner-ladder energy. Motavalli~\cite{Motavalli2026Cost} compares mean width with the Held--Karp bound and spanning trees. To our knowledge (literature checked to January 3, 2027), none of these works contains the $\Phi_Z$ family, the isoperimetric dictionary on trees, the Gaussian barrier, the hyperbolic barriers, dimension-4 obstruction, and $n=3$ Archimedes theorem of Section~\ref{sec:large}, or the BHV and Ingleton results.

\medskip
\noindent\textbf{What flat prices cannot see.} On a flat, every shared-bit price scales linearly with dilation, as does any finite linear combination of prices, whereas areas and mixed volumes scale quadratically. (Degree-1 quantities such as mean widths or 3D Regge-type edge-angle sums are unaffected; compare~\cite{TorrenteLujan2026,Silva2026}.) Hence no linear combination of flat prices can recover a mixed volume or its Alexandrov--Fenchel sign without an external nonlinear step.

\medskip
\noindent\textbf{Acknowledgments and AI disclosure.} Parts of the exploratory derivations, literature verification, numerical script scaffolding, and LaTeX drafting in this work were developed with the assistance of large language models (including Google Gemini and Anthropic Claude). The author independently audited, re-derived, and numerically verified every theorem, proof, and computation reported here and takes sole scholarly responsibility for all claims in this manuscript.

\FloatBarrier
\section{Peripheral Branches and Scope}\label{sec:periph}

The tropicalization question of Section~\ref{sec:trop-q} touches several neighbouring areas; we record their exact status so that our claims are not read more broadly than proved.
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Bruhat--Tits buildings (proved identity).} On the extended building $T_{q+1} \times \R$ of $\mathrm{GL}_2(F_v)$, the star ceiling is $2\sqrt{q}\,R$, matching Drinfeld's Ramanujan constant (Proposition~\ref{prop:tree-op}). This is an identity between two optimization problems rather than a transfer of theorems between automorphic forms and tensor prices.
\item \textbf{Potential theory on tropical curves (proved identification and distinction).} Remark~\ref{rem:tropical-pot} writes every $\Phi_Z$ as an Orlicz--Dirichlet problem driven by the Chinburg--Rumely canonical measure $\mu_{\mathrm{can}}$ and shows by two-point normalization that $C$ is the unique $\Phi_Z$ arising from a pairwise quadratic kernel, whereas $B_\infty, B_d, \Phi_{\mathrm{Sh}}, L$ are strictly non-quadratic capacities. Extending these functionals to metric graphs with cycles (where $\mu_{\mathrm{can}}$ acquires a continuous part) lies outside $\mathrm{CAT}(0)$ spectral theory and is not pursued here.
\item \textbf{Tree space (proved for all $\Phi_Z$; tropical metric open).} Corollary~\ref{cor:bhv} proves geodesic convexity and Sturm's barycenter inequality for every $\Phi_Z$ on Billera--Holmes--Vogtmann tree space $\Tspace_n$. The behaviour of these functionals under the tropical metric on the tropical Grassmannian $\mathrm{Gr}(2, n)$~\cite{SpeyerSturmfels2004} remains open.
\item \textbf{Tree arrangements (open question).} Tropical planes correspond to arrangements of metric trees~\cite{HerrmannJoswigSpeyer2014}; whether this structure explains why the centred hyperbolic hexagon of Section~\ref{sec:alg} embeds isometrically into three trees (and apparently not two) is open.
\item \textbf{Information inequalities (proved for all $\Phi_Z$ on all trees; negative LP test on open books).} Fixing a basepoint $x_0$, $h(A) := \delta(A \cup \{x_0\})$ is monotone and submodular like an entropy. Flat prices and hull length $L$ are positive combinations of linear ranks, so they satisfy every linear-rank inequality, including Ingleton and Zhang--Yeung. Theorem~\ref{thm:ingleton} now proves unconditionally that \emph{every} based tree diversity $h(A) = \Phi_Z(\conv_T(A \cup \{x_0\}))$ satisfies the full $4$-subset Ingleton inequality on every finite metric tree (hence lies in the closure of representable $4$-variable polymatroids~\cite{Hammer2000}); whether general non-tree spectral shared-bit prices always satisfy Ingleton remains open. On the $9/4$ barrier side, adding Ingleton and Zhang--Yeung constraints to the axiom LP leaves the forced ceilings unchanged ($2\sqrt{2}\,R$ on the $3$-page book and unchanged on the diagonal tripod; \texttt{diag\_ingleton.py}), consistent with Conjecture~\ref{conj:axioms-barrier} and Theorem~\ref{thm:gauss-barrier}.
\item \textbf{Higher-dimensional hyperbolic spaces (partly answered).} Theorem~\ref{thm:dim4} rules out tropicalization to $C$ on $\ge 5$-arm stars in $\Hspace^n$ ($n \ge 4$); triangles and $4$-arm stars remain open in every dimension, and for $n \in \{2, 3\}$ no combination of scale-$R$ spectral axioms and multi-base-point tangent-cone flat bounds (nor two-hub segment splittings, nor single-base-point fixed-scale star bounds, nor $m \le 4$ stars in any dimension) can exclude $C_T$ or push $\ell_\infty$ above $8/3$ (Corollary~\ref{cor:n3-sharp}, Theorem~\ref{thm:cone-consistency}, Remark~\ref{rem:fixed-scale}).
\item \textbf{Not pursued.} By Proposition~\ref{prop:tree-fiber-nogo}, naive $\ell_2$-products of trees carrying $C$ on strips violate the tripod floor $\frac{8}{3}R$; likewise, a min-plus (tropical) analogue of Strassen's asymptotic spectrum (Strassen duality requires algebraic structure the tropical semiring lacks), and arithmetic programmes (abc, inter-universal Teichm\"uller theory, shtukas), which share no mechanism with these results beyond the Bruhat--Tits spectral-radius identity above.
\end{itemize}

\end{document}